\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{needspace}
\usepackage[margin=1.16in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Planar first-passage times under independent edge redraws},
  pdfauthor={Mark Gladden - Astra 6.3}}
\title{Planar first-passage times under independent edge redraws}
\author{Mark Gladden - Astra 6.3\\[3pt]\small EQP.ai research laboratory}
\date{}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\lVert #1\rVert}
\allowdisplaybreaks[2]
\begin{document}
\maketitle
\begin{abstract}
Conditional on specified intermediate results of Fluctuations and curvature in planar first-passage percolation (Hexagon 2612.02098v1), we estimate the effect of independent edge redraws on planar point-to-point passage times. The edge law is atomless, bounded and bounded away from zero, and the slopes range over a compact interval on which the absolute derivative of the shape profile is smaller than the minimum edge time. For horizontal length $n$ and edge redraw probability $p$, the correlation is comparable to $(1-p)/(1+pn^{1/3})$ uniformly for $0\le p\le 1$. We obtain matching bounds for the correlation loss, the covariance derivative and the expected number of common geodesic edges, including the independent-copy endpoint. A translation comparison for a crossing with exterior endpoint prices gives a summable error across height scales. We derive a spectral size estimate and prediction formulas for independent masks. A separate static argument for observation sets chosen independently of the field gives a sharp budget curve for a single request and a budget threshold for separated families of requests. The one-field inputs are assumed in their stated forms.
\end{abstract}

\section{Model and results}

Consider travel from the origin to the east along the square lattice with independent uniform edge times on $[1,2]$. A redraw probability of $n^{-1/6}$ leaves almost all the weights in place on a trip of horizontal length $n$. Under the stated hypotheses, the result below gives correlation of order $n^{-1/6}$ for the two trip times. Their common edges still have expected number of order $n^{2/3}$. Both statements concern the random variation about the mean travel time, which is of order $n$.

Let $\nu$ be atomless, supported in $[a,b]$ with $0<a<b<\infty$ and $a=\operatorname{ess\,inf}\nu$. Put independent weights of law $\nu$ on the unoriented nearest-neighbor edges of $\mathbb Z^2$. Write $F$ for the free passage time from $0$ to $(n,k)$ and $D$ for the time in the strip $0\le x_1\le n$ with the vertical edges of its two faces removed. Every own strip between two sites with different first coordinates has this convention. Adjacent own strips thus have disjoint edge sets. A simple face-to-face crossing touches each face only at its endpoint. Write $g(q)=\mu(1,q)$ for the time constant in the slope chart, and take
\[
 q=k/n\in I,\qquad I\Subset(-1,1),\qquad
 \sup_{q\in I}|g'(q)|<a .
\]
Throughout, $I$ is a compact interval. Reflection gives $g'(0)=0$, so this includes an interval around the axis. We enlarge $I$ in advance to a compact interval inside the same open conditions, retaining room for a further fixed small slope perturbation. In particular $a-|g'|\ge\kappa>0$ on the working chart.

For a function $f=F$ or $D$, write $f^p$ for its value with each weight independently replaced by an independent weight of law $\nu$ with probability $p$. Put
\[
 C_f(p)=\Cov(f,f^p),\quad R_f(p)=C_f(p)/C_f(0),\quad
 \mathcal D_f(p)=-C_f'(p),\quad
 \Gamma_f(p)=\E|\gamma\cap\gamma^p|,
\]
where $\gamma$ and $\gamma^p$ are the respective minimizing edge sets. Uniqueness follows by conditioning on a differing edge of two distinct simple paths and taking a countable union. This also gives simultaneous uniqueness in the deterministic graphs used below. A coordinate competitor and $a>0$ give deterministic linear length and search bounds for bounded-slope endpoint pairs. Walk substitutions are allowed, with loop erasure when a simple competitor is needed.

\begin{theorem}\label{th:main}
Assume the intermediate results of \cite{P} specified in Section~\ref{sec:inputs}, in the forms stated there. Let $N=n^{1/3}$. For all sufficiently large $n$, uniformly over the indicated slopes and $0\le p\le1$, both graphs satisfy
\begin{align}
 R_f(p)&\asymp \frac{1-p}{1+pN},&
 1-R_f(p)&\asymp\min\{pN,1\},\\
 \mathcal D_f(p)&\asymp \frac{n}{(1+pN)^2},&
 \Gamma_f(p)&\asymp \frac{n}{(1+pN)^2}.                 \label{eq:main}
\end{align}
The variance is comparable to $N^2$, so the covariance has order $N^2(1-p)/(1+pN)$ and its loss has order $N^2\min(pN,1)$. Derivatives at $0,1$ are one-sided. In particular $R_f(0)=1$, $R_f(1)=0$, and two independent geodesics have expected overlap comparable to $N$.
\end{theorem}

Along any sequence of admissible slopes, correlation tends to one exactly when $pN\to0$ and tends to zero exactly when $pN\to\infty$.

The free theorem treats, in this conditional regime, time decorrelation and small-noise overlap as posed by Ahlberg, Deijfen and Sfragara \cite[Conjectures 5 and 4]{ADS}. Their Theorem 2 gives stability of the time and sublinear overlap on the respective sides of the variance-over-length scale. Their Proposition 10 gives the covariance formula, and Proposition 19 bounds a co-influence by the probability of common use times a factor of order $(1-p)^{-1}$ for $p<1$. Dembin and Elboim \cite[Theorem 1.2]{DEcross} prove noise sensitivity for quantile indicators of minimum left-to-right crossing times with two-point weights. Their square result in part (3) assumes additional limit-shape geometry. Basu, Sidoravicius and Sly \cite[Proposition 2.17]{BSS} use multiscale chaos to improve a variance bound in rotationally invariant first passage. The Brownian last-passage overlap transition of Ganguly and Hammond \cite{GH} and the stronger stability and subsequential dynamics of Bhatia \cite{Bhatia} concern Ornstein--Uhlenbeck dynamics. In directed lattice last passage, Ahlberg, Deijfen and Sfragara \cite{ADSlpp} resample whole site weights, and Ahlberg, Hillairet and Toropova \cite{AHT} prove time decorrelation under bit resampling of geometric weights. Da Silveira and Bouchaud \cite{SB} predict a disorder crossover and residual correlation for directed polymers from intersections, consistent with the order $1/(pN)$ when the redraw difference has root-mean-square amplitude proportional to $\sqrt p$. Static coalescence and edge-use estimates of Dembin, Elboim and Peled \cite{DEP,DEPi} are closely related to the crossing geometry.

Here is the structure of the proof. Average passage times over completions of a common base. At a column, let $B_s^2$ be the mean squared mass of the resulting conditional first-height distribution in bins of width $s^{2/3}$. A block variance bound costs $O(s^{2/3}B_s^2)$, and a local derivative lower bound at $p s^{1/3}$ small earns $\Omega(sB_s^2)$. A relative local probability estimate makes both bounds valid at a selected height. Their combination first gives power decay. This supplies mixing for finite lists of shorter crossing times. Section~\ref{sec:sharp} proves the sharp step, a small relative bound on the squared difference of adjacent sliding-bin probabilities. It compares two vertical translations with the same exterior prices and uses common edges to identify exact physical middle heights. The relative errors sum over scales, giving the log-free law. The nested-scale estimates and shared-edge argument are related to the boundary response method in \cite[Sections 25 and 27]{P}. Here the matching charges are for the conditional distribution of an interior height under independent edge redraws.

\section{Conditional one-field estimates}\label{sec:inputs}

All references in this section are to the indicated version of \cite{P}. Its condition (U) holds because the support is bounded and has no atom at $a$. We use Theorem A, (1.1)--(1.2), and (23.16)--(23.17) on the enlarged chart. Thus the variance and centered fourth moment are bounded in the units $Q_r=r^{1/3}$, $W_r=r^{2/3}$ used here, with a matching variance lower bound. The source's units are uniformly comparable. Its equations (18.1)--(18.3) define the corresponding tangent and reduced cost, which we write as
\[
 P_q(x)=x_2-qx_1,\qquad
 \ell_q(x)=g(q)x_1+g'(q)P_q(x),\qquad
 A(\pi)=T(\pi)-\ell_q(\operatorname{disp}\pi).
\]
The excess $K(r,w)=r[g(q+w/r)-g(q)-g'(q)w/r]$ has quadratic core with curvature bounded above and away from zero. The first coordinate coefficient of $\ell_q$ is positive since $g(q)\ge a$ and $|q|<1$. A walk with nonpositive horizontal displacement has reduced cost at least $\kappa$ times its length. All estimates allow translated charts and reversal followed by central reflection. Constants are uniform in the chart, and comparability of units is absorbed in strict inequalities involving cutoffs.

We use the following further inputs. A stretched exponential tail means a bound $C\exp(-cv^c)$ for $v\ge1$, with the exponents allowed to change between uses.
\begin{enumerate}
\item Proposition 18.4, (18.9), gives, outside probability $Ce^{-cv}$, a lower bound for every walk starting in a prescribed $r$ by $W_r$ cell, or ending in such a cell. For displacement $(l,ql+w)$ the bound in $Q_r$ units is
\[
 c|w|/W_r+c l_-/r-C(v+l_+/r).
\]
Lemma 19.1 gives a uniform stretched exponential tail for the own-strip time minus the free time at bounded physical slope. Lemma 19.2, (19.6)--(19.9), compares reduced costs simultaneously for horizontal lengths comparable to $r$ in a fixed multiple of an $r$ interval. The free lower bound is $(1-\varepsilon)K-E$ for all offsets, and the own-strip upper bound is $(1+\varepsilon)K+E$ for $|w|\le u_* l$. For endpoints of offset at most $M W_r$, $E/Q_r\le C(Z+\log(2+M))^C$ with $Z$ of uniform stretched exponential tail. Proposition 19.3, (19.12), bounds all visits at distances $r$ to $2r$ from an endpoint in $W_r$ units, with stretched exponential tail, for the free and strip paths. Reversal gives the other endpoint.
\item Equation (20.3) bounds the expectation of the supremum of a product over edge-disjoint witnesses by the product of the expected individual suprema. The families are deterministic and the factors nonnegative decreasing functions of walk cost. Corollary 20.4, (20.5), gives $L^d$ norm at most $C_d(1+H)^3$ for the mass of a fractional vertex cover of strip crossings from an interval of length $H W_r$ with reduced cost at most $H Q_r$. Such a cover assigns nonnegative weights totaling at least one along each crossing. Lemma 20.5, (20.6), bounds the number of distinct middle visit lists by the product of two cover masses for bracketing pieces in a common geodesic graph. Lemma 20.6, (20.7)--(20.8), bounds the total first-hit cell variation and negative piece costs in $Q_r$ units by $O(m)$ for $m$ subdivisions of comparable length $r$, with its stated initial-height and total-cost bounds and failure $Ce^{-cm}$.
\item Lemma 21.2, (21.4)--(21.5), controls the range, subcosts and same-column modulus of walks with endpoint bounds $H W_r$ and reduced cost at most $H Q_r$. With $2\le M\le r$ its modulus at column separation $2r/M$ is $CHM^{-\rho_0}W_r$ on the common control, with failure $Ce^{-cH}$. We use Lemma 21.3 and its proof of a positive probability of a uniformly favorable crossing in a fixed tube. In particular, for fixed endpoint allowance and any fixed saving $K_0Q_r$, reserve end quarters for (19.9) connections to anchors and divide the middle into a large fixed number $m$ of pieces. Favorable anchor crossings give total savings of order $m^{2/3}Q_r$. Their events use disjoint strips. Choose $m$ after the end cost bound and enlarge the tube using the all-walk range estimate. This yields a positive probability of the saving for every allowed pair in the two faces.
\item Proposition 21.4 is used for a finite attained priced minimum with a box in which substitutions between the same endpoints are feasible. The exterior fixes prices and the target $Z$. At length $r\ge C_0 m$, for $1\le R\le m^\gamma$ and $0<d_0\le Q_r/(20\sqrt m)$ in the source's units, the conditional probability of an optimum within $d_0$ of $Z$ and a simple crossing on a $d_0$-optimal path with range $RW_r$ and reduced cost $\le RQ_r$ is $O(m^{-\gamma})$. Lemma 21.5 treats prices fixed outside the middle half, with endpoints in the outer quarters. For any fixed closed subinterval of the open middle half and any $d_1$, its conditional diameter failure on the common control is at most $H^{-d_1}$ when $r\ge H^L$, slack $\le H^{-L}Q_r$ and $M=\lceil H^{40}\rceil$. We use the absorbing modulus in that proof to apply the assertion to walks. Erasing loops preserves endpoint prices and forces a surviving visit in each tested column. Its height and that of each erased visit differ by at most the same-column modulus on the original walk, which is $o(W_r/H)$ at the given $M$. Taking a slightly tighter target accounts for this change. The unconditional control failure is added separately. We use the proof of Lemma 21.6 with the quantitative 21.5 estimate and cover moments below.
\item Proposition 21.8 and the independent-fields bound in its proof control the existence of edge-disjoint simple crossings at length $r\ge Cm^2$ with endpoint and upper reduced cost bounds $m^\gamma$ in their respective units. In every column their joint visit diameter must be at most $m^{-2}W_r$. The error is $C\exp(-cm^c)$. In using its proof we keep the deterministic restrictions on the pair when separating the fields.
\end{enumerate}
These estimates and the specified parts of their proofs in \cite{P} are hypotheses. The deductions below include the relative probability estimates needed when a path selects the height at which a local estimate is used.

\section{Product calculus}\label{sec:product}

Given an iid base $X$, form $U,V$ by independently keeping each base coordinate with probability $\rho=\sqrt{1-p}$ in each completion, using fresh variables otherwise. Conditional on $X$ the completions are independent. Marginally their coordinate pairs have the redraw law. Put $T_\rho f=\E[f(U)\mid X]$. For the orthogonal product components $f_S$, centered in each coordinate of $S$ and constant off it,
\begin{align}
 C_f(p)&=\Var T_\rho f
       =\sum_{S\ne\varnothing}(1-p)^{|S|}\norm{f_S}_2^2,\\
 \mathcal D_f(p)&=\sum_e D_e(p),&
 D_e(p)&=\E\Var_x\big(\E[f(U_{-e},x)\mid X_{-e}]\big).
                                                         \label{eq:product}
\end{align}
The last sum counts each component once per member of $S$ with power $|S|-1$. In particular $\mathcal D_f$ decreases and the covariance loss is increasing and concave. By exchangeability, the one-coordinate variance at $p=0$ is the mean squared positive cost increase on resampling that coordinate. Such an increase requires use by the old optimizer and is at most $b-a$. The length bound yields
\[
 \mathcal D_f(0)\le Cn,qquad
 \E(f(U)-f(V))^2\le Cpn .                              \label{eq:small}
\]
The latter also holds with $n$ replaced by the length of any fixed bounded-slope local strip.

Write $h_e=\Prob(e\in\gamma(U),\ U_e\ge a+\eta\mid X)$, where $\eta>0$ is small and fixed. Given the completed off-edge variables the cost is $\min(A+x,B)$, with the natural constant or affine convention if one class is missing. On the event that the threshold $B-A$ is at least $a+\eta$, the increment between $x\in[a,a+\eta/4]$ and $x'\in[a+\eta,b]$ is at least $3\eta/4$. Elsewhere the increment is nonnegative. Both intervals have positive mass. The threshold law given the base depends only on $X_{-e}$ and the event defining $h_e$ implies the threshold event. Averaging the increments before squaring in the two-argument variance identity proves
\begin{equation}
 D_e(p)\ge c_\eta\E h_e^2.                            \label{eq:cap}
\end{equation}
In particular the first spectral level $\mathcal W_1=\mathcal D_f(1)$ is at least $c N$. To see this, count $n$ horizontal first advances in a fixed $O(W_n)$ tube. They are there with probability bounded below by 19.3 and a dyadic union bound. The probability that any admissible simple path has at least $n/2$ edges below $a+\eta$ is at most
$4^{Cn+1}2^{Cn}\nu([a,a+\eta])^{n/2}$, since its length is at most $Cn$. Choose $\eta$ small, so this tends to zero. Cauchy--Schwarz over $O(nW_n)$ edges and \eqref{eq:cap} now give the bound, for either graph. The squared marginal use probabilities have the same lower bound by this count, even without the weight test.

\section{Local comparisons and a reference family}\label{sec:local}

\subsection{A uniform reduced-cost comparison}

We record the grid argument used in the following sections. Fix longitudinal separations in a compact multiple of $r$, and a window of transverse size polynomial in $H$ in $W_r$ units. For any fixed accuracy and failure powers, if $r\ge H^L$ with $L$ sufficiently large, rounding endpoints at meshes $\delta r,\delta W_r$ changes reduced costs by at most $C H^C\delta^{1/7}Q_r$ outside the requested failure. Here $\delta=H^{-J}$ with $J$ fixed, and $L$ can increase with $J$. With fixed faces the comparison can retain the middle piece. This includes simultaneous comparisons of own-strip and ambient distances in deterministic bands, as follows.

By 19.2 and (18.9) from both endpoints all intermediate offsets and positive reduced subcosts are bounded by a polynomial in $H$ in their scale units. For $v$ between $c\sqrt\delta r$ and $O(r)$ cover the time interval by $O(1+r/v)$ intervals of size $O(v)$ and use 19.2 there. A large fixed power of $H+\log(r/v)$ in the additive allowance pays for the counts, the offset cells and the desired failure. At each of these scales relative displacements lie in the quadratic chart by the crude bound and $r\ge H^L$. For consecutive visits at distances $v,2v$ from an endpoint, with signed offset increments $z,z'$, choose $2^{-1/3}<\theta<1$. If $|z|/W_v>\theta|z'|/W_{2v}$, the discrepancy $|z-z'/2|$ is at least $(1-2^{-1/3}/\theta)|z|$. The gain of the chord over the sum of the two excesses is at least $cz^2/v$. Each excess is at most $C z^2/v$. Choose the relative error in 19.2 small enough to absorb it into this gain. Optimality, or substitution of the chord comparator between the same visits, then gives
\[
 |z|/W_v\le\theta|z'|/W_{2v}
                         +C(H+\log(r/v))^C .
\]
Use first hits from the left and the reversed first hits from the right. Iteration gives an offset allowance $C(H+\log(1/\delta))^C W_{\sqrt\delta r}$ at cuts of distance comparable to $\sqrt\delta r$ from each end. The cuts can be chosen the same for both endpoint pairs. Join the new endpoints to the old cuts by own-strip crossings. Their excesses and the lower allowances for the removed pieces are bounded by $C(H+\log(1/\delta))^C\delta^{1/6}Q_r$. The tangents account exactly for displacement under concatenation. Reversing the comparison and decreasing the exponent to $1/7$ proves the assertion. For moving faces use the free minimizers for the splice, and then sandwich with 19.1. For fixed faces the old middle and the two joins already form a walk in the strip.

In this and subsequent grid arguments the use of 19.1 over all lattice pairs costs at most a polynomial in $r,H$ times a stretched exponential in $H^{-A}Q_r$ for a fixed $A$. This is smaller than any prescribed inverse power of $H$ when $r\ge H^L$ with $L$ large after $A$. On a grid of polynomial cardinality in $H$, \eqref{eq:small} gives squared redraw difference $O(pQ_r)$ in normalized units. Chebyshev and the oscillation bound therefore give, for each fixed $D_0$, simultaneous differences at most $H^{-D_0}Q_r$ with failure at most $H^{-D_0}$ if
\begin{equation}
 r\ge H^L,\qquad pQ_r\le H^{-L}.                       \label{eq:local}
\end{equation}
Choose the mesh for the accuracy, then $L$ for the grid size and length cutoffs. For fixed endpoints the ambient-window distance lies between the free distance and the own-strip distance restricted to that same window. When a deterministic transverse boundary is imposed, take the endpoint windows strictly inside it, with room for the chord and the excursion allowance. Applying (18.9) and 19.2 in a slope chart within $O(1/Q_r)$ of the chord confines the unrestricted own-strip minimizers to that larger window. In this chart the chord increment is $O(W_r)$, and summing over the polynomial number of chart and endpoint cells is paid for by logarithmic tail allowances. The observable comparison uses both distances in the deterministic window. The unrestricted estimates bound the probability of escape and the cost discrepancy on the event of confinement.

\subsection{Short crossings share a linear number of reference edges}

\begin{lemma}\label{lem:reference}
Fix an endpoint allowance $D_1 W_l$ on the faces of a strip $[-l,l]$ about a given slope line. For any requested fixed failure probability, for $l$ sufficiently large and $pQ_l$ sufficiently small, there is a reference set determined by $V$, of at most $Cl$ edges in the middle third, such that every $U$ optimizer of an allowed pair shares at least $cl$ of its edges of weight at least $a+\eta$ with it. Constants may depend on the allowances and failure probability. In a tube of width $M W_l$ the assertion with tube-restricted paths and a reference set contained in the tube holds with failure at most $M^{-D_2}$, for any fixed $D_2$, by choosing $M$ sufficiently large and then the length and noise cutoffs. The set can always be truncated to its size cutoff.
\end{lemma}

\begin{proof}
First pass from 21.8 to the coupled fields. For each deterministic allowed pair keep edge disjointness and the two cost bounds and drop all optimality requirements. Conditional on all but one weight pair, the union event is the union of two lower intervals with probabilities $u,v$, one for either copy. Its coupled probability is
\[
 (1-p)\max(u,v)+p(u+v-uv)\le u+v-uv .
\]
Separating the edges successively and then applying the independent-fields estimate from the proof of 21.8 proves the coupled bound. One can use finite exhaustion since the list of pairs is countable.

We give a local implication in a window of half-width $20r$. A first crossing minimizes in the window, and a second segment is optimal there between vertices $u,v$ shared with the first, in order on the two paths, at distances $4r$ to $8r$ on opposite sides of the center. The first crossing endpoints and the two vertices have offset at most $H W_r$. With failure $O(H^{-D_0})$ under \eqref{eq:local}, the two pieces between $u,v$ share an edge in each target slab at distances $r$ to $2r$. The bound also holds for a center moved by at most $r/100$ in a fixed window by allowing anchor distances $3.9r$ to $8.1r$ and testing a fixed mesh of smaller slabs of length comparable to $r/10$ contained in the moving targets.

Indeed 19.2 and (18.9) give polynomial range and upper subcost bounds, including for the second segment which can leave its own interval. Cover the cheap early and late crossings of the first path in bands at distances $12r$ to $14r$, exterior to the middle half. For the early crossing stop at its first inner hit and for the late one start at its last inner hit. Their cover product mass is at most $H^A$ off a failure $O(H^{-D_0})$ by 20.4. The bands have a deterministic finite transverse restriction by their cost and window bounds. Covers can be taken measurably by a fixed selection from the finite linear program. For all vertex pairs in these two bands use 21.5 with parameter $H'=H^J$. Given the exterior, the expectation of the bad product mass on common control, with the mass cutoff, is at most $H^{A-Jd_1}$. Markov at $1/2$ and one unconditional control failure give the desired probability. Each first path carries product mass at least one and hence has a good charged pair.

For every visit $z$ of the second segment in a target slab, insert two first-field own-strip crossings via $z$ between $u,v$. Compare both with ambient distances in the second field and compare the ambient distance from $u$ to $v$ back to the first field. The slack costs at most three comparison errors by \eqref{eq:local}. Extend along the old first path to the good charged pair. The resulting walk satisfies the polynomial height and cost bounds needed by 21.5 and visits $z$. Its all-visit conclusion, with the walk modulus, gives joint diameter in every column of the two slabs. Extract actual simple crossings by taking the last preceding left visit and first right hit, and use the coupled disjoint bound. For the choices, first fix the polynomial range and cost bounds, then take the parameter $m$ of 21.8 a large enough power of $H$ to dominate them and bound failure. Choose $J$ for diameter $O(W_r/H')\le m^{-2}W_{\rm slab}$, increase $d_1$ for the cover error, then choose the slack precision and finally $L$ for \eqref{eq:local}, 21.5 and the length cutoff $c r\ge Cm^2$. The failure test refers to the implication in the window graph. Bounds proved using free extensions only bound its probability.

At the initial scale apply the same reasoning with outer bands at distances $.65l$ to $.8l$. Take a good charged pair on each $U$ optimizer and let its companion be the $V$ geodesic for that pair in the same strip. The splice through a second-field visit now has the charged pair as its own endpoints. A fixed mesh of slabs of width comparable to $l/2000$ gives meetings on both sides of every center $|j|\le l/100$, at distances $R$ to $2R$ for any $l/200\le R\le l/40$. The failure can be made arbitrarily small by first choosing the fixed cutoffs, then the mixing accuracy via $pQ_l$ small and $l$ large. In $V$ use the whole deterministic family of allowed pairs in the two outer bands. Keep the optimizers meeting the enlarged range and cost bounds and take the union of their middle-third edges. In each flanking band take the early crossing before the first visit to the middle third or the late crossing after its last visit, respectively. Use the last left visit before the chosen right hit in each crossing so the band's vertical face edges are unnecessary. The subcost bounds ensure that these two families are covered by 20.4. They have bounded product mass with arbitrarily high fixed probability. All the optimizers are in one graph, so a pair charged by two paths identifies the same ordered subpath by uniqueness. Equation (20.6) bounds the number of middle lists by the product mass. A list determines all its middle edges, since the portion between any two consecutive listed vertices is the unique optimizer between them in the common graph. Each such edge list has length $O(l)$ by the linear length bound for the full optimizer. Return the empty reference set if the union exceeds its chosen $Cl$ cutoff. The construction uses only $V$, although the assertion that it works for all the $U$ paths is a joint event.

We verify that the meetings persist down to a fixed scale on a positive fraction of the centers, uniformly over the paired paths. Take radii $r=r_0 4^j$ with top radius the largest at most $l/40$, and work in the central half with a first-hit mesh of spacing between $r/200$ and $r/100$, rounding $r_0$ to allow integral spacing. Let $m=l/r$. From the initial range and cost bounds, the sum of reduced costs between the outer cuts of this mesh is $O(Q_l)$, by the two outer lower bounds (18.9). Late returns from the final cut into the working windows would cost $\Omega(l)$ with both other parts bounded below by $-O(Q_l)$, so they are excluded.

For a first-hit piece starting in one specified cell let $d_-$ be its maximum depth to the left of its starting column and let $z$ be its net offset increment. The prefix to a leftmost visit of offset increment $v$ costs at least $c(d_-+|v|)$ after reduction. Apply (18.9) to the suffix from that visit with tail allowance $A+C_1\log(2+d_-/r+|v|/W_r)$, summing over depth and height cells. With error $Ce^{-cA}$ its negative allowance is bounded by
\[
 C Q_r\big(1+A+d_-/r+\log(2+d_-/r+|v|/W_r)\big).
\]
For large $r$ the displacement terms absorb into half the prefix up to $O(Q_r)$. Averaging the resulting lower bound with (18.9) for the whole piece shows that the supremum of
\[
 \big[-A(\pi)/Q_r+c_0|z|/W_r+c_0 d_-/Q_r\big]_+
\]
has a uniform exponential tail. Here $[x]_+=\max(x,0)$. For a fixed array of start cells the exponential of a small constant times this score is a decreasing function of the cost for each deterministic piece. By (20.3) its product supremum on disjoint pieces has expectation at most $\exp(Cm)$. The sum of the scores dominates a constant times the cell variation plus $\sum d_-/Q_r$, minus $Cm$, since $Q_l/Q_r=m^{1/3}$. On a violation of the bound $K m$ keep half the resulting exponential penalty for the variation when summing over arrays. The sum over signed increments costs at most $(\sum_{j\in\mathbb Z}e^{-c|j|})^{Cm}$ and the initial cell has $O(1+m^{2/3})$ choices. The probability is at most $Ce^{-cKm}$ for large $K$, for all paths satisfying the initial range and cost bound. This extends 20.6 to the backward depths that occur here.

Discard the projections of pieces with $d_-\ge r/100$, with a buffer of $25r$ on both sides. The projection of such a piece, including its buffers, has length at most $C(r+d_-)$, hence at most $C'd_-$. The depth budget therefore bounds the discarded length by $O(mQ_r)$ for each path. On the remaining center groups the running horizontal maximum differs from the current column by at most $r/10$ in the window, since each piece ends at the next first cut and the cut spacing is at most $r/100$. Thus inherited meetings are ordered, the second segment stays in the window, and both vertices occur on the first path's window crossing. The latter can be taken from last left before first right, with the two vertices well inside. Discard groups for which the total variation of either array in a neighborhood of $25r$ exceeds $H_r^\xi$, for a small fixed $\xi>0$. Each increment is counted in a bounded number of groups, so the fraction discarded is $O(H_r^{-\xi})$. Test the range first in each path's own first-hit cell chart. The first hits nearest distances $21r$ on either side have offsets $O(H_r^\xi W_r)$ there by the variation bound. The pieces between those hits stay in the enlarged $24r$ window on the backward-depth event. The left cut precedes all visits needed in the smaller window. After the right cut a return into the smaller window would violate the depth bound or the exclusion of the late return from the final cut. Apply 19.2 to the upper comparator and (18.9) from both endpoints to the intervening piece. With the tail allowance a small power of $H_r$, its range is $C(H_r^{2\xi}+H_r^{C\xi})W_r$. The common vertices inherited from the parent lie on both pieces, so the two chart origins differ by at most twice this range. Use the first path's chart for the local implication. Choose $\xi$ small to fit its endpoint and anchor bounds. The two range tests can be defined by the implications for subpaths optimal in the enlarged window, and the meeting test uses the smaller window. All subpieces for these tests are optimal in the indicated graph by restriction.

For clarity, put $H_r=H_0\min(m,r)^\beta$ and choose the local failure power $D_0$ large. The tests in a class of disjoint windows are independent for a deterministic subsequence of their chart cells. For $k$ failed groups in one such class, the count and the probability bound give
\[
 C m^C (Cm/k)^{Ck}(C H_r^{-D_0})^k .
\]
The count chooses $k$ positions and the signed increments in the two subsequences of total variation $O(m)$, with polynomially many initial cells. It sums only the subsequence of bad cells. A bounded coloring suffices. Take $k=\lceil m/H_r^\xi\rceil$. For $m\le H_0^{2\xi}$ the sum of this bound over geometric scales can be made small by increasing $D_0$ and $H_0$. For larger $m$, $k\ge m^{1/2-\beta\xi}$. Taking $D_0$ larger than the fixed power from the count times $\xi$ leaves a geometric-scale summable tail, made arbitrarily small by increasing $H_0$. Outside these exceptions the lost fraction is $O(H_r^{-\xi})$, including the case $k=1$ where there are no failures in the class. Choose $\beta$ after $L$ so that $\beta L<1/4$ and $\beta\xi<1/4$. The length and noise tests hold uniformly since
\[
 H_r^L\le H_0^L r^{\beta L},\qquad
 pQ_r H_r^L\le (pQ_l)H_0^L m^{\beta L-1/3}.
\]
The sum of $r^{-2/3}$ is bounded by a constant times $r_0^{-2/3}$. For the other losses use $H_r^{-\xi}\le H_0^{-\xi}(m^{-\beta\xi}+r^{-\beta\xi})$. Along the scale sequence these are geometric sums from opposite ends, with $m\ge40$ and $r\ge r_0$. The total loss can be made small by taking $H_0$ and then $r_0$ large. The first application is one scale below the top radius, so the initial anchor distances give distances $4r$ to $8r$ at that application. Each successful application supplies the anchors at the next scale. A positive fraction of the central centers reach $r_0$, and each terminal common edge serves at most $O(r_0)$ integer centers. Thus their distinct number is at least $cl$. Finally the simple path count with at least $cl/2$ cheap edges, now with polynomially many starts, is bounded by
$\operatorname{poly}(l)4^{Cl+1}2^{Cl}\nu([a,a+\eta])^{cl/2}$. Choose $\eta$ after the density $c$.

For locality at error $M^{-D_2}$ first fix the tube width $M$. Initial endpoint and subcost cutoffs for the necessary reference endpoint family can be chosen polynomial in $\log M$ by (18.9) and 19.2. The original allowed paths and the entire deterministic family of reference paths with these endpoint cutoffs stay in the tube with failure at most $M^{-D_2-2}$ for large $M$, by the simultaneous range bounds. Define the test using tube optimizers. On no escape they equal the unrestricted ones. The size cutoff and later parameters of the proof can be made as large as needed after $M$. The noise threshold and lower length cutoff are chosen last. This establishes the stated local failure.
\end{proof}

\section{Relative estimates for a selected crossing}\label{sec:selection}

Take either global graph, a column $i$, and $d=\min(i,n-i)$. Let $Y$ be the integer height of the first visit to $i$, in a coordinate with a rounded origin at $q i$. Use partitions into integer bins of width comparable to $W_s$, and define
\[
 b_k(s)=\Prob(Y\in I_k(s)\mid X),\qquad
 B_s=\norm{(b_k(s))}_2 .
\]
The vector norm takes the $L^2$ norm in probability of the $\ell^2$ norm over bins. By 19.3 a fixed $O(W_d)$ window has positive unconditional mass. Cauchy--Schwarz and grouping bins with bounded overlaps give
\begin{equation}
 B_s\gtrsim(s/d)^{1/3},\qquad
 B_s\lesssim B_t\lesssim(t/s)^{1/3}B_s\quad(s\le t\lesssim d).
                                                               \label{eq:group}
\end{equation}
Let $V_s(K)$ be the analogous norm of the conditional probabilities of touching boxes of radius $s$ longitudinally and half-width $K W_s$, each centered at a bin's center in the slope chart. We prove
\begin{align}
 V_s(K)&\le C(1+K)B_s,                                      \label{eq:touch}\\
 \norm{\big(\Prob(Y\in I_k(s),E_k\mid X)\big)_k}_2
 &\le C(J^C\sqrt\delta+J^{-2}) B_s .                       \label{eq:rare}
\end{align}
In \eqref{eq:rare}, $E_k$ is a local event of marginal probability at most $\delta$ in a box of dimensions $Ls$ by $LW_s$ about bin $k$, $J\ge C L^2$, and $d\ge 4 J^2s$. Only a finite number of auxiliary fields is needed per application. The joint vectors of original and auxiliary weights are independent over edges with iid marginals. The auxiliary coupling can differ deterministically with the edge or with the bin. Conditional norms may include their independent bases when the original completion still uses $X$ alone.

\subsection{Regular radii}

Fix a bin center $y$ in offset coordinates and take dyadic radii $t=2^j s$ through $t_0\in(d/4,d/2]$. Write $x_t^-,x_t^+$ for the first visit to $i-t$ and last visit to $i+t$. The indicated segment contains all visits in this band. In $J_t$ retain internal edges with offset at most $K W_t$ from $y$, omitting both vertical face edge sets. Subdivide each side of $i$ at distances $0,s,2s,4s,\ldots$, keeping the face-omitted edge sets of the resulting bands. These bands use disjoint edge vectors. At each such band of length $u$ let $Z_u\ge1$ be an integer control with uniform stretched exponential tail for the following observable tests. Use (18.9) from and to cells and the lower bound of 19.2 on in-band walks. For the upper bounds use own-strip distances. Use these tests also in charts $q+j/Q_u$ in a fixed neighborhood, with the upper bound in each chart on its admissible slope range. In units $Q_u$ the errors are bounded by
\[
 C(Z_u+\log(2+M))^C
\]
for endpoint allowances $M W_u$ in the original chart and for the chart nearest the chord of the pair. To obtain such controls, take logarithmic allowances for cell and chart indices in the tail bounds, then sum. For the nearest chord chart the endpoint mismatch of the displacement is $O(W_u)$ and $|j|\le C(1+M)$. Splitting at any visit and using the two lower bounds gives excursion from the chord at most $C(Z_u+\log(2+M))^C W_u$. The tests hold with this form in every marginal under consideration by a union bound. The probability estimates use unrestricted lower bounds, and the tests use only the band edges.

We give the deterministic estimates for concatenating these tests. Cap the convex excess in slope by the tangent lines at a small tolerance $\pm v_0$, with slopes of absolute value below $\kappa/2$, and write $\bar K$ for the perspective of the capped function. From an advancing walk between two cuts extract a crossing of each band by taking its first right hit and the last left visit preceding that hit. The first right hits are ordered. Between two successive crossings the gap starts and ends on their common face. The initial and terminal gaps also have zero horizontal displacement. Each gap costs at least $\kappa$ times its length after reduction, even if it leaves the tested region. This decomposition also applies to the left portion of the walk, read in increasing overall displacement from the left cut to $i$. Suppose $Z_u\le Z(r/u)^\sigma$ out to radius $r$ for small fixed $\sigma$, the endpoints have offsets at most $M W_r$, and define $V W_r$ as the sum of absolute transverse crossing increments and gap lengths. The additive errors sum to at most
\[
 C Q_r (Z+\log(2+M+V))^C .
\]
The additional cell factor $(r/u)^{2/3}$ enters only inside a logarithm. The contribution of that logarithm and the scale envelope is controlled by
\[
 \sum_{j\ge0}2^{-j(1/3-C\sigma)}(1+j)^C<\infty,
 \qquad u=2^{-j}r .
\]
Here $\sigma$ is small enough that $1/3-C\sigma>0$. Each length occurs at most a bounded number of times. The crossing energies and gaps dominate $(1-\varepsilon)\bar K$ of the total displacement by convexity and the cap slope bound. Since $\bar K(u,w)\ge c|w|/Q_u-CQ_u$, they also dominate $cV Q_r-CQ_r$, with a positive fraction of the unscaled gap length retained. Use a fraction of the linear bound to absorb the logarithm in $V$, since any positive multiple of $V$ dominates $\log^C(2+V)$ up to a constant. This gives the lower bound
\[
 (1-2\varepsilon)\bar K-CQ_r(Z+\log(2+M))^C .
\]
Keeping a fixed fraction of the linear bound instead gives $cVQ_r-CQ_r(Z+\log(2+M))^C$. Suppose the walk has reduced cost at most $L_0Q_r$. The linear bound controls $V$, and hence all crossing endpoints and all gaps. The lower bounds for the other crossings give an upper bound of order $Q_r$ times a polynomial in $1+M+Z+L_0$ on the cost of a single crossing. Split that crossing at any visit and apply (18.9) from its initial and final cells. At band length $u$, the transverse allowance coming from the $Q_r$ cost is of order $Q_r W_u/Q_u\le W_r$. The logarithmic cell allowances, multiplied by $W_u$, are also bounded by a polynomial in $1+M+Z+L_0$ times $W_r$. This proves the range bound for all visits. A walk with small relative slope change has an upper comparator formed by joining rounded chord points at the cuts. The chord energies sum to $K$ with an $O(1)$ rounding error per cut, absorbed by the geometric sum of errors. Work strictly inside both the upper slope tolerance and the quadratic core. The chord chart range gives confinement of the comparator within
\begin{equation}
 C(1+M+Z^C)W_r                                             \label{eq:chord}
\end{equation}
of the line through $y$ after decreasing $\sigma$. The same upper and range comparisons bound a minimizing full strip crossing between such pairs, using lower bounds on each crossing and deterministic bounds on gaps.

Let $z$ be the first visit at $i$, and $X_r$ the maximum absolute offset displacement from $z$ to $x_r^\pm$ divided by $W_r$. If the parent slopes are in the inner half of the core, the estimates imply
\begin{equation}
 X_r\le\theta X_{2r}+C(1+Z)^C,qquad
                         2^{-1/3}<\theta<1 .                \label{eq:contract}
\end{equation}
Here $Z$ envelopes the tests to $2r$ as above, with a fixed change of constant. On the side attaining the maximum, if $X_r>\theta X_{2r}$ the half-slope differs from the parent slope by at least $(1-2^{-1/3}/\theta)X_r/Q_r$. The Jensen gap of the capped energies of the two halves over the parent is at least $c Q_r\min(X_r^2,Q_r X_r)$ by integrating the curvature from the parent toward the larger deviation up to the cap. Each capped energy is at most a constant times this quantity since both deviations are $O(X_r/Q_r)$, and the parent energy is uncapped. Choose the relative errors sufficiently small and absorb logarithms of the endpoint allowances into the gap. When testing at different radii, center the estimate at $z$ or use $|Y-y|\le W_s$, so the endpoint allowances are at most $C(1+X_r+X_{2r})$ at length $r$. On the left compare the reversed segments. Substituting the upper parent competitor into the optimal segment proves \eqref{eq:contract}. The child slopes can be outside the core.

For each band, keep the conditional mean $Z_u^{(t)}$ of its full control given its retained edge vectors in $J_t$. The filtration increases with $t$. Doob's $L^k$ inequality for $k\ge2$ gives uniform stretched exponential tails for the maxima of these means and the full controls, since their $L^k$ norms grow at most polynomially in $k$. The band maxima are independent across disjoint bands. Call $t$ regular if the indicated segment has range and absolute reduced cost at most $H_*W_t,H_*Q_t$ about $y$ and $Z_u^{(t)}\le H(t/u)^\alpha$ on all its bands. Choose $\alpha$ sufficiently small for the preceding estimates with $2\alpha$ and for $\theta 2^{C\alpha}<1$. Fix $H$ large, $H_*$ a sufficiently large polynomial in $1+H$, $K$ after both, and the bottom scale sufficiently large. The following properties specify how large these choices must be.

First, a fresh completion of the retained vectors to full bands has probability at least $1/2$ of $Z_u\le C_\alpha H(t/u)^{2\alpha}$ for all $u$, by conditional Markov and the geometric sum. With $K$ large, \eqref{eq:chord} gives an upper crossing between the indicated endpoints in $J_t$, in both fields if there is an auxiliary field. This existence is a property of the retained edges. The first right hit follows $z$. Suppose a return to the left face occurs between $z$ and that hit. The highest subdivision cut reached before the return is at or to the right of $i$ and strictly left of the right face. The gap from its first hit to its last visit before the next higher cut contains the return. This gap has length at least $2t$, so its reduced cost is at least $2\kappa t$. The other pieces have a combined lower bound of $-C Q_t$ using the retained band tests and nonnegative gap costs. This contradicts the regular cost bound for large bottom scale. The resulting crossing contains $z$, uses no vertical face edges, and minimizes in $J_t$ by substitution into the global path. In the good completion, use the upper comparison on its opposite-face endpoint pair and the range bound on every full-strip minimizer with this upper cost. The full-strip minimizers stay in $J_t$ for $K$ large, so the crossing selected in the old configuration still minimizes over the entire fresh strip. The probability bound $1/2$ holds with the old configuration fixed, including the selected endpoints.

Next, for any prescribed $D$ and each fixed bin, first regularity at $t$ on bin selection implies a local event $E_t$ using only $J_t$ with $\Prob(E_t)\le C_D(s/t)^D$. To prove this let $M_u=2\max_{r\le t} Z_u^{(r)}$, over radii containing that band. On regularity at $t$, choose in each band an extension with $Z_u\le 2Z_u^{(t)}$. These choices exist separately by conditional Markov and use disjoint bands. In computing \eqref{eq:contract} at smaller $r$ the upper comparisons fit in $J_t$. By \eqref{eq:chord} the endpoint contribution is at most $CH_*W_t$ and the remaining contribution is at most $C H^C(t/r)^{C\alpha} W_r\lesssim H^C W_t$. The original lower comparisons on the indicated segment need only the retained crossings. Thus the deterministic recurrence may be used without testing actual exterior weights. Set
\[
 L_r^*=\max_{s\le u\le t} M_u2^{-\alpha|\log_2(u/r)|}.
\]
For a parent radius $v\ge r$ its control envelope is at most $C L_r^*(v/r)^\alpha$. As long as the parent slopes are small, iteration gives
\[
 X_r\le C\theta^{\log_2(t/r)}(1+H_*)+C(1+L_r^*)^C.
\]
After a fixed number of scales the first term is at most one. At $L_r^*\le H$, the endpoint allowances are then polynomial in $H$ and the small-slope upper comparison is feasible by the bottom cutoff. Optimality bounds the indicated segment's reduced cost by that comparator, and the lower comparison bounds its negative cost. The linear bound on $V$, followed by splitting a crossing at each visit, gives the polynomial range bound on that segment including its gaps. For every constituent band of length $u\le r$, the definition of $L_r^*$ also gives $Z_u^{(r)}\le H(r/u)^\alpha$. Choose $H_*$ to dominate these range and cost polynomials. The radius $r$ is then regular. If the iteration first reaches a nonsmall slope at $r$, then $r^{1/3}\le C(1+L_r^*)^C$, for a bottom cutoff large relative to $H_*$. Increase that cutoff so $L_r^*>H^2$ in this case. The remaining number of scales, bounded by $C(1+\log L_r^*)$, is charged to one band attaining the maximum. Otherwise a band with $M_u>H$ spoils at most $C(1+\log(M_u/H))$ radii. Hence first regularity at $t$ implies
\begin{equation}
 \log_2(t/s)\le C_*+
 C\sum_u \one_{M_u>H}(1+\log(M_u/H)).                     \label{eq:logcharge}
\end{equation}
The coefficient $C$ of the sum is independent of $H,H_*$. The event defined by this inequality is local. Index the band variables separately on each side of $i$, so they are independent even for bands of the same length. The exponential moment of each summand tends uniformly to one as $H$ grows, by the stretched exponential tails. If there are at most $C_b(1+j)$ bands for $j=\log_2(t/s)$, exponential Markov at parameter $\lambda$ gives a bound of the form
\[
 C_\lambda e^{-\lambda j}
 \left(\sup_u \E\exp(\lambda C\one_{M_u>H}
                  (1+\log(M_u/H)))\right)^{C_b(1+j)} .
\]
Take $\lambda>D\log 2$ with room, then $H$ so the bound is $C_D2^{-Dj}$. This proves the assertion for $E_t$.

At the top radius instead use actual full controls in addition to the conditional maxima. The initial displacement has a stretched exponential tail by 19.3 at distances comparable to $d$ from the nearer end, including by reversal. Exclude a nonsmall initial slope with stretched exponential error in $d$. Incorporate the initial displacement as one extra top term in $L_r^*$, using $\theta<2^{-\alpha}$. Its contribution is again a logarithmic charge. Cauchy--Schwarz separates its exponential moment from that of the independent band sum. The same estimate as \eqref{eq:logcharge} gives, for the no-regular event $N_k$ intersected with selection of bin $k$, probability $C_D(s/d)^D$. A bounded number of scales can be paid for by the constant. This completes the regularity and extension arguments.

\subsection{The exterior mark and the conditional norm}

For a center $y$ and radius $t$, let $M(t,y)$ be the following exterior event. Permit pairs on the two faces within $H_*W_t$ of $y$. The sum of the two exterior distances to and from a pair plus its intervening tangent, minus $H_*Q_t$, must be no larger than the best cost avoiding internal edges of $J_t$. Require a finite pair price. The original prefix to the first left visit and suffix from the last right visit are exterior, so the mark holds on regularity. On the mark an independent fill of $J_t$ forces a touch with probability at least $\kappa_0>0$. In fact the favorable crossing consequence of 21.3 in Section~\ref{sec:inputs}, at endpoint allowance $H_*W_t$ and saving $(H_*+1)Q_t$, strictly beats avoidance. Increase $K$ to fit these crossings. If the avoiding cost is infinite the same comparison applies. Exterior distances and path substitutions are taken in the original graph. In particular the argument includes free paths.

For an inside event $E$ of marginal probability $\delta$, the conditional probabilities of $M$ and $E$ given their respective bases are functions of independent coordinates. Write them as $m,e$. The conditional chance of touch, projected onto the exterior base, is at least $\kappa_0 m$. Hence
\begin{equation}
 \E (me)^2\le\delta\E m^2,\qquad
 \norm{m}_2\le\kappa_0^{-1}\norm{\Prob(\gamma\text{ touches }J_t\mid X)}_2.
                                                               \label{eq:mark}
\end{equation}
For the first inequality, conditional independence gives the product $me$ as an upper bound on the selected mass, and $\E e^2\le \E e\le\delta$. For the second, average the forced-touch comparison first over the inside base, then apply the contraction onto the exterior base. Auxiliary replacements can differ by bin since the last norm uses only the original completion. A box about a fine center at radius $t$ fits in a fixed enlargement about the nearest radius-$t$ center. At most $O((t/s)^{2/3})$ fine centers map to each such coarse center, which is the multiplicity in the squared norm. Using $E_t$ yields a norm bound for the first-regular vector at radius $t$ of
\begin{equation}
 C_D (t/s)^{1/3-D/2}V_t(K+2).                              \label{eq:tail0}
\end{equation}
For the top remainder use
$\Prob(N_k)\le \min(C_D(s/d)^D,Ce^{-c(|y_k|/W_d)^c})$ with the origin on the slope line. For any variables $L_k$ uniformly bounded in $L^4$, Jensen and Cauchy--Schwarz give
\[
 \sum_k\E\left|\E[L_k\one_{N_k}\mid X]\right|^2
 \le C\sum_k\Prob(N_k)^{1/2}
 \le C_D(d/s)^{2/3-D/4}.
\]
In the last step take the geometric mean of the two probability bounds. Higher moments allow range weights and summable tails for additional shift conditions by H\"older.

To prove \eqref{eq:touch}, start with fixed large $K$. When $s\asymp d$, the expected number of touched boxes is bounded by 19.3 with a dyadic sum toward the nearer end, so $V_s(K)=O(1)$ and $B_s\gtrsim1$. If the first regular radius is at most $Js$, its touched-box vector is bounded by convolution of the total bin vector with a kernel of norm $O_K(J^{2/3})$ in $\ell^1$. At larger radii use the kernel of norm $O_K((t/s)^{2/3})$ on \eqref{eq:tail0}. The top remainder costs $O(B_s)$ by the moment bound just proved and \eqref{eq:group}. More explicitly, at a given offset shift $j$ multiply by $(1+|j|(s/d)^{2/3})^3$ and pay its moment from 19.3, then sum the reciprocal weight over $j$. All powers of $d/s$ are paid by increasing $D$. The finite supremum of $V_s(K)/B_s$ at fixed $i,n$ has coefficient at most $C_D\sum_{2^k>J}2^{k(4/3-D/2)}$ from the large radii, using bounded shifts for $K+2$ and grouping. Fix large $D$ and then $J$ so this coefficient is below $1/2$. Absorption proves \eqref{eq:touch}, and covering by shifts gives arbitrary fixed box multiples. In particular the first-regular norm is at most $C_D(t/s)^{-D}B_s$ for any prescribed $D$, allowing the regularity constants to depend on it.

For \eqref{eq:rare}, start the construction at a dyadic radius $r_*\asymp L^2s$ large enough to contain the local box and keep the original fine centers. On bin selection, the first-regular argument works with this starting radius since $|Y-y|\lesssim W_s\le C W_{r_*}$. For $t\le Jr_*$, bound the selected bad mass by the intersection of the mark with the local event $E_k$. Equations \eqref{eq:mark}, \eqref{eq:touch} and \eqref{eq:group} give a norm bound $C\sqrt\delta(t/s)^{2/3}B_s$ per radius. Their sum is at most $C J^{4/3}\sqrt\delta B_s$ up to a fixed constant since $r_*/s\lesssim J$. At larger radii the same bound with $\sqrt\delta$ replaced by $C_D(t/r_*)^{-D}$ follows from the local implication of first regularity. Summing gives at most $C_D J^{4/3-D}B_s$. For the no-regular term the squared-norm bound is at most $C_D(d/s)^{2/3}(d/r_*)^{-D/4}$. Divide its square root by the lower bound in \eqref{eq:group} and use $d/r_*\gtrsim J$, $r_*/s\lesssim J$. Taking $D$ large proves \eqref{eq:rare}. The exponent on $J$ in its first term is fixed independently of the marginal probability $\delta$. The independence in the argument is between the deterministic inside and outside coordinate sets.

\section{Block charges and a power bound}\label{sec:power}

For a band of width at most $s$ about $i$ in the global strip, partition edges by midpoint into blocks of height $W_s$. Replace the base coordinates in block $j$ by an independent copy, denoted $X^{[j]}$. Form $U^{[j]}$ using the same completion coins and fresh weights as for $U$. Then, for $d\ge C_0s$ and $s$ above a fixed cutoff,
\begin{equation}
 \sum_j\E\big(T_\rho f(X^{[j]})-T_\rho f(X)\big)^2
                                      \le C Q_s^2 B_s^2.       \label{eq:uppercharge}
\end{equation}
By exchangeability and Jensen for the positive part, it suffices to bound the squared norm of the conditional means of $(f(U^{[j]})-f(U))_+$ given the two bases. An increase requires the old optimizer to use block $j$. If $Y$ selects bin $k$ and its first regular radius with this auxiliary field is $t$, then $|j-k|\le C(t/s)^{2/3}$. Replace from the first left to the last right visit using the new crossing of cost at most $C Q_t$ after reduction. The exterior is unchanged. For each fixed difference $j-k$, use the first-regular vector estimate from \eqref{eq:tail0} and \eqref{eq:touch}. Summing norms over offsets at radius ratio $R=t/s$ costs $C_D Q_s B_s R^{1-D}$, summable over dyadic $R$.

On the top remainder cut at $t_0\asymp d$. The increase in $Q_d$ units is bounded by a variable with all fixed moments uniformly in the replaced block. Use 19.3 for the endpoint offsets, 19.2 for a same-displacement upper competitor and the old lower cost. If the displacement is outside the upper cost's tolerance, its range variable $Z$ in $W_d$ units satisfies $Z\ge c d^{1/3}$. A coordinate route costs $O(d+ZW_d)\le C Z^2 Q_d$ in this case. The shift restriction is $|j-k|\le C(1+Z)(d/s)^{2/3}$. The weighted no-regular estimate following \eqref{eq:mark}, with the reciprocal cubic shift weight, sums this remainder with arbitrarily large polynomial saving in $d/s$. This proves \eqref{eq:uppercharge}. In an end block of width a fixed multiple of $s$, replace the path up to its last visit at twice the width, or use reversal. The same estimates for the old prefix and the replacement from the fixed endpoint give $O(Q_s^2)$ without a bin factor. End-block boundaries and interior bands use half-open midpoint assignments with replacement cuts outside the assigned block.

For the reverse charge there are fixed constants such that, uniformly for $s\ge s_0$, $d\ge C_0s$ and $pQ_s\le c_0$,
\begin{equation}
 \sum_{|e_1-i|\le C_1s}D_e(p)\ge c_1 s B_s^2.                \label{eq:lowercharge}
\end{equation}
Here $e_1$ is the first coordinate of the midpoint of the edge. Discard first-regular radii beyond $J_0s$ and the no-regular term at norm cost at most $B_s/8$, fixing $J_0$ and then $C_0$ large. In each of the remaining finitely many scales around each center apply Lemma~\ref{lem:reference} in a tube of width $M W_t$. The actual crossing at regularity is confined and optimal there. The family for this lemma depends only on $V$. The local failure probability is at most $M^{-D_2}$. Apply \eqref{eq:rare} with $J$ a sufficiently large fixed multiple of $(M J_0)^2$ and enlarge $C_0$ to fit. First fix $D_2$ larger than the required polynomial power of the box cost, then take $M$ large, and finally take $s_0$ larger and $c_0$ smaller for Lemma~\ref{lem:reference}. Thus the extra lost norm is at most $B_s/8$. No lower bound on the shared density uniform in $M$ is needed.

Let $b'_k$ be the conditional successful mass, so $\norm{b'}_2\ge B_s/2$. The union reference $\mathcal R_k(V)$ has at most $Cs$ edges in a fixed enlarged tube. Before conditioning, $cs$ times the success indicator is dominated by the sum of intersections of the actual path's edges of weight at least $a+\eta$ with $\mathcal R_k(V)$. The intersection sum bounds the success indicator before conditioning. Its summands contain only an event in $U$ and an event in $V$, so conditional independence given $X$ gives
\[
 cs b'_k\le\sum_e h_e\Prob(e\in\mathcal R_k(V)\mid X),\qquad
 c^2s^2(b'_k)^2\le Cs\sum_{e\text{ in tube }k}h_e^2 .
\]
For the last step, if $r_e=\Prob(e\in\mathcal R_k(V)\mid X)$, then $\sum_e r_e^2\le\sum_e r_e\le Cs$ because the size cutoff is deterministic. Apply Cauchy--Schwarz over the tube. Summing over bins gives bounded edge multiplicity, so \eqref{eq:cap} proves \eqref{eq:lowercharge}.

Partition the global strip into bands of width $s$ with two end blocks of widths comparable to $C_0s$. If $s_0\le s\le c_2 n$ with $c_2$ small enough, then Efron--Stein for $T_\rho f$, \eqref{eq:uppercharge} and \eqref{eq:lowercharge} imply
\begin{equation}
 C_D(p)\le A s^{2/3}+ B s^{-1/3}\mathcal D_D(p),\qquad
 \mathcal D_D(p)\ge c n(s/n)^{2/3}\quad(pQ_s\le c_0).
                                                               \label{eq:differential}
\end{equation}
Indeed the derivative neighborhoods have bounded overlap. The second estimate follows by using \eqref{eq:group} on the central bands. By Theorem A and 19.1 the standard deviations in the two graphs differ by at most a constant, so $C_D(0)\asymp N^2$.

On $a_n=n^{-1/3}\le p\le p_0$ take $s=\lfloor c_3p^{-3}\rfloor$, choosing $c_3$ small and then $p_0$ small. Absorb constants to obtain $C_D+B p C_D'\le A p^{-2}$. For $0<\epsilon<\min(1,1/B)$, the derivative of $p^\epsilon C_D$ is at most $(A/B) p^{\epsilon-3}$ by nonnegativity of $C_D$. Integration from $a_n$ gives $p^\epsilon C_D(p)\lesssim a_n^{\epsilon-2}$. Below $a_n$ use the variance bound and above $p_0$ use the spectral inequality $C_D(p)\le (1-p)C_D(p_0)/(1-p_0)$. In particular
\begin{equation}
 C_D(p)\lesssim n^{2/3}(1+pn^{1/3})^{-\epsilon}.              \label{eq:power}
\end{equation}
This applies to every shorter strip and uniformly throughout the enlarged compact chart.

For $p\le a_n$ the lower derivative in \eqref{eq:differential} with $s\asymp n$ gives $\mathcal D_D(p)\gtrsim n$. Above $a_n$ through $p_0$ the same bound with $s\asymp p^{-3}$ gives $\mathcal D_D(p)\gtrsim Np^{-2}$. Integrate on $[0,p]$ through $a_n$ for the loss and use monotonicity beyond it. The upper loss follows from \eqref{eq:small} and the variance. For the covariance integrate the derivative on $[p,2p]$ for $a_n\le p\le p_0/2$, use monotonicity below $a_n$, and use $(1-p)\mathcal W_1$ above $p_0/2$. This gives both the loss and the desired covariance lower bound independently of the sharper upper argument.

\section{Conditional height probabilities}\label{sec:height}

We first state two consequences of the preceding estimates. The redraw parameter $p$ is the same at all scales. The notation $H$ in the rest of the proof denotes a growing accuracy parameter, independent of the fixed regularity cutoffs of Section~\ref{sec:selection}.

\paragraph{Mixing a finite list.}
The coordinate pair with the redraw law is associated. Conditional on its first entry $x$, the second entry has a distribution stochastically increasing in $x$. One-dimensional association for the conditional law of the second entry and then for the conditional means proves association of the pair. Independence between edges and successive conditioning give association of the whole collection. For a list of increasing normalized reduced costs $Z_j$, and a real function $G$ with coordinate Lipschitz constants $a_j$, let $L(z)=\sum_j a_j z_j$. Applying association to $L+G,L-G$ across the two copies and adding the appropriate inequalities gives
\begin{equation}
 \Var\E[G(Z(U))\mid X]
 \le \Cov(L(Z(U)),L(Z(V)))
 \le\left(\sum_j a_j\sqrt{\Var\E[Z_j(U)\mid X]}\right)^2 .
                                                               \label{eq:mix}
\end{equation}
The last bound is conditional independence and Cauchy--Schwarz. For a polynomial-size list of own-strip costs at lengths comparable to $l$, with polynomial coordinate constants in a parameter $h$, \eqref{eq:power} bounds the left side by $h^C(pQ_l)^{-\epsilon}$. Thus one obtains any fixed inverse power of $h$ by requiring $pQ_l\ge h^L$ with $L$ large. This ensures $l\ge h^{3L}$ and that the slopes of the polynomial window used on a grid remain on the enlarged chart. Projection onto a subset of the base further contracts the centered norm.

\paragraph{Testing middle heights.}
In a strip of length $2l$, allow opposite-face endpoints within $D_1 W_l$. For bins of width $W_l/h$ in a bounded multiple of the transverse unit there are tests $0\le G_I\le1$ of polynomial-size lists of normalized own-strip times, with polynomial coordinate Lipschitz constants. For $l\ge h^L$, $h\ge2$, these tests dominate the event of an allowed optimizer visiting bin $I$ simultaneously except with probability $O(h^{-D_0})$. Their bounds are
\begin{equation}
 \E G_I\le C/h,\qquad \E\Big(\sum_I G_I\Big)^2\le C.        \label{eq:test}
\end{equation}
The constants are polynomial in $1+D_1$ when the allowed window is polynomial in $h$. Here and below the mesh, length and slack powers can be selected for any prescribed $D_0$ first.

Use a mesh $h^{-J}W_l$ on the two faces and on the middle column, enlarging the allowed windows by a mesh. For each triple with middle site in the enlarged bin, form the sum of the two half-strip costs minus the full cost for that triple's pair, all in reduced and normalized units. Take the minimum over triples and a linear cutoff equal to one up to $h^{-A}$ and zero above $2h^{-A}$. On the simultaneous 19.1 and grid oscillation tests, rounding the three sites of an exact visit gives a value at most $h^{-A}$ by taking $J$ large after $A$. Each positive test witnesses a walk of slack at most $2h^{-A}Q_l$ for its own endpoints, through the enlarged bin. This construction has the stated Lipschitz constants by the minimum inequality.

We give the quantitative covering for these witnesses. By 19.2 and (18.9) the range and subcosts for all near paths have a common envelope $Z$ in scale units with every fixed moment bounded polynomially in $1+D_1$. At deterministic dyadic range and cost cutoff $2^j$, take the two outer covers in the proof of 21.6. For a walk, erase loops separately in the early and late band crossings before charging the covers. Their costs only decrease and the surviving charged vertices still occur on opposite sides of every middle visit of the original walk. Write $K_j$ for their product mass. Its $L^d$ norm is at most $C_d(1+2^j)^6$ by 20.4 and H\"older. At the random level containing $Z$, any fixed moment of $K_j$ is bounded by summing the square root of the corresponding doubled moment times $\Prob(Z>2^{j-1})^{1/2}$. Higher moments of $Z$ make this sum polynomial in $1+D_1$. For the exceptional-pair estimate test every deterministic level below a large polynomial cutoff in $h$. Conditional on exterior to the middle half, charge to each covered pair 21.5 with parameter $h^{J_1}$ and slack sufficiently small. The expected bad mass on control at each level is at most $\E K_j(h^{J_1})^{-d_1}$. Choose $J_1,d_1$ large for diameter $\le W_l/(10h)$ and the prescribed error. Choose $A$ large after them and the length power after the mesh. Markov, summing over the levels, charges a mass cutoff of $1/2$, with one common control failure and the tail of $Z$ above the cutoff. Representatives separated by more than $W_l/(10h)$ have disjoint good charged-pair sets of mass at least $1/2$ each. This follows from substitution on the subpaths between charged pairs and the diameter bound for the walks. Thus $O(1+K_j)$ intervals of that width cover the witness heights and meet at most that many enlarged bins, up to a fixed factor. On failure the deterministic bin count is polynomial, paid by increasing the error power. This proves the second moment bound. For one fixed bin, average integer vertical translates of the witness event over $0,\dots,\lfloor W_l\rfloor$. Their endpoint windows fit inside a single enlarged window. An interval of the covering accounts for $O(1+W_l/h)$ translates. The moment bound and stationarity give the first bound in \eqref{eq:test}. This argument translates the witness event, so it does not require translation invariance of the rounded grid.

\paragraph{Combining the tests with selection.}
For a coarse bin of width $W_T$, use the regularity construction starting at $T$. At first regular radius $l$ let $A_I$ be the event that an allowed crossing in a full fresh extension has an optimal middle visit in fine bin $I$. Let $E_l$ be the local first-regular event and $M(l,y)$ the exterior mark. The conditional selected mass for $I$ at this radius is bounded pointwise by
\begin{equation}
 2\Prob(M(l,y)\mid X_{\rm out}),v_I,qquad
 v_I=\E[\one_{E_l}\one_{A_I}\mid X_{\rm in}].              \label{eq:extension}
\end{equation}
Indeed fix the old sample first. At least half of its extensions preserve optimality for the chosen crossing. Only then drop selection, bounding it by the local event and the exterior mark. Draw the extension outside the box independently even of the old outside base. This gives the factorization. An independent base can be attached to the new part of the extension for \eqref{eq:mix}.

With $h_l$ the ratio of $W_l$ to the fine width, $v_I\le\E[G_I\mid X_{\rm in}]+e$ for a common exceptional probability $e$ with $\E e\le h_l^{-D_0}$. Hence $\E v_I\le C/h_l+O(h_l^{-D_0})$. Write $\mu_I=\E G_I$ and $\xi_I=\E[G_I\mid X_{\rm in}]-\mu_I$. Multiplying $v_I\le\mu_I+\xi_I+e$ by $v_I$ and taking expectations bounds $\E v_I^2$ by $\mu_I\E v_I+\norm{\xi_I}_2+\E e$. This yields
\[
 \E v_I^2\le (C/h_l)\E v_I+O(h_l^{-20})
\]
after imposing a sufficiently large power in $pQ_l\ge h_l^L$ and $D_0$. For $O(h_l)$ relevant bins the sum of the unconditioned masses is at most $\E[\one_{E_l}\sum_I G_I]+O(h_l^{1-D_0})$. Cauchy--Schwarz with \eqref{eq:test} bounds the first term by $C\Prob(E_l)^{1/2}$. Thus
\begin{equation}
 \sum_I\E v_I^2\le C h_l^{-1}\Prob(E_l)^{1/2}+C h_l^{-10}.    \label{eq:fine}
\end{equation}
For the maximum, use $v_I\le\E G_I+(\E[G_I\mid X_{\rm in}]-\E G_I)+e$. Bound the $L^2$ norm of the largest absolute fluctuation by the square root of the sum of the $O(h_l)$ variances. With the same choice of large powers, $\norm{\max_I v_I}_2\le C/h_l$. These estimates combine rarity with small-bin probability and apply before selecting any fine bin.

\section{A summable translation estimate}\label{sec:sharp}

Use integer sliding windows, set $s=\lceil w^{3/2}\rceil$, and put
\[
 b_y^w=\Prob(Y\in[y,y+w)\mid X),\qquad
 A_w^2=\frac{W_d}{w^2}\sum_y\E(b_y^w)^2 .
\]
Writing $b_y=b_y^w$, the identity $b_y^{2w}=b_y+b_{y+w}$ gives
\begin{equation}
 A_w^2-A_{2w}^2=\frac{W_d}{4w^2}\sum_y\E(b_y-b_{y+w})^2 .
                                                               \label{eq:identity}
\end{equation}
Averaging the $w$ aligned grids and grouping by bounded overlap yields $A_w^2\asymp (W_d/w)B_s^2$.

The comparison below prices a local crossing while keeping the actual exterior fixed. The two shifts use the same prices and the same label grid. Their conditional means can then be compared by \eqref{eq:mix}, provided the labels in each shift identify the physical crossing height to precision smaller than $w$. We prove that for large $H$, if $pQ_s,d/s\ge H^{C_{\rm in}}$, then
\begin{equation}
 A_w^2-A_{2w}^2\le C H^{-c} A_w^2 .                           \label{eq:relative}
\end{equation}
Choose $u=\lceil s H^B\rceil$, $T=\lceil u H^{3/2}\rceil$, and $h=W_T/w\asymp H^{1+2B/3}$. Here $B$ is large and fixed, chosen below. Partition the height chart into patches $P_j$ of width $\lceil W_T\rceil$. The maximum $b_j^*$ runs over starting positions in the patch or its immediate neighbors, with fixed enlargements allowed. We first show
\begin{equation}
 \norm{(b_j^*)}_2\le C h^{-1}\log(2+h)B_T.                  \label{eq:max}
\end{equation}
Each sliding window is covered by at most two aligned fine windows, with a bounded number of splits at coarse boundaries. For each dyadic $l$ from $T$ to $hT$, apply \eqref{eq:extension} and the maximum estimate for $v_I$ with $h_l=W_l/w$. By \eqref{eq:mark}, \eqref{eq:touch}, and grouping in \eqref{eq:group}, the norm over coarse centers of the mark factors is at most $C(l/T)^{2/3}B_T$. Independence gives the product with $C/h_l$. It equals $C B_T/h$ per radius. The required height test and mixing inequalities hold simultaneously at these radii by taking $C_{\rm in}$ large after $B$, since $h_l\lesssim h^{5/3}$. Above $hT$ use the arbitrarily high-power regularity tail on the entire coarse mass, and the weighted top bound. Their sum is $O(h^{-1}B_T)$. This proves \eqref{eq:max}, with no factor counting the $w$ possible origins inside a fine bin.

For a patch let $J$ be the internal edges of its slope-aligned box in the band $[i-u,i+u]$, omitting the two sets of vertical face edges. Keep $U$ on $J$ and complete the entire rest of the face-omitted band independently of the old configuration and its base, to obtain $U^*$. The actual exterior is the complement of $J$ in the original sample. Given any actual exterior, $U^*$ has the law of a full iid band. Given the exterior and the inside base, its law instead uses the retained-base completion on $J$. The following bookkeeping is in the vector norm over patches, conditional on the base and averaged over any auxiliary randomness.

\begin{enumerate}
\item Use the exterior gate $G$, the union of marks of \eqref{eq:mark} for the patch center and its neighbors at dyadic radii $T$ to $H^2T$. Their boxes contain $J$, so the gate is exterior. By \eqref{eq:touch}, grouping, and the mark inequality,
\begin{equation}
 \norm{(\Prob(G\mid X_{\rm out}))}_2\le C H^3 B_T,       \label{eq:gate}
\end{equation}
since the norm per radius is at most $C(l/T)^{2/3}B_T$. For each patch, the intervals with starts in it, or with starts shifted forward by $w$, can see first heights only in the patch or an immediate neighbor. On selection of any of these coarse bins, a first regular radius at most $H^2T$ implies the gate. The remaining mass in this finite neighborhood has norm $O(H^{-10}B_T)$ by the first-regular and top tails with sufficiently large fixed powers.
\item Except for mass of norm $O(H^{-10}B_T)$, an actual path relevant by its first height or by touching $J$ is regular in the following sense. Between the first left and last right visits at radius $u$, its offsets are within $H^{1/4}W_u$ of $Y$, there is no backward return spanning $u/20$, and the segment stays inside the time range $[i-2u,i+2u]$. Indeed apply first regularity at the selected $u$-bin. Up to radius $H^{1/8}u$ the range is $O(H^{1/12}W_u)$, smaller than the allowance. Between two same-column visits a vertical route bounds the segment length by $b/a$ times their separation, including in the free graph. A return spanning $u/20$ within the indicated segment gives two visits to a column whose intervening subpath makes at least $u/20$ horizontal steps. The same argument applies to an excursion outside $[i-2u,i+2u]$, since the segment starts at $i-u$ and ends at $i+u$. The visits have vertical separation $O(H^{1/4}W_u)=o(u)$, so the direct vertical route rules out that subpath by optimality. All columns used for the comparison lie strictly between the global faces, including in the strip problem. A first regular radius $l>H^{1/8}u$ allows the bin to affect patches within $CW_l$ or the immediate neighbors. The matrix of assignments from $u$-bins to patches has row counts $O(H+(l/u)^{2/3})$ and column counts $O(1+(l/u)^{2/3}/H)$, so its $\ell^2$ norm is at most $CH(1+l/u)^2$. Multiply by $C_D(l/u)^{-D}B_u$ and sum, choosing $D$ large, using $B_u\lesssim B_T$. The top term has the same bound with arbitrarily high saving by the weighted range estimate. This also pays for touches with first height outside the patch.
\item A seam comprises offsets within $10H^{1/2}W_u$ of a patch boundary, allowing the additional shift by $w$. Its mass has norm at most $C H^{-1/2}\log(2+h)B_T$ by \eqref{eq:max}, since at most $C(1+hH^{-1/2})$ fine windows cover each such margin. With the preceding regularity, a touch from outside the patch requires a seam visit of the first height. A core first height is one beyond the seam margins inside the patch.
\item A test on the independent band whose failure probability given the actual exterior is $O(H^{-30})$ costs $O(H^{-12}B_T)$ on the gate. More generally write $o$ for the actual exterior and $x_b,x_o$ for the inside and outside base. For an error $L$ computed using $o$, the inside field and independent extension randomness, if
$\sup_o\norm{\E[L\mid o,x_b]}_{L^2(x_b)}\le\varepsilon_*$,
then
\[
 \norm{\E[\one_G L\mid X]}_2
 \le \varepsilon_*\norm{\Prob(G\mid x_o)}_2
\quad\text{entry by entry}.
\]
Indeed, at fixed $x_o$ the integrand in the conditional expectation over $o$ is $\one_G(o)\E[L\mid o,x_b]$. Its $L^2$ norm in $x_b$ is at most $\one_G(o)\varepsilon_*$. Minkowski gives $\varepsilon_*\Prob(G\mid x_o)$ before taking the remaining norm. An indicator of a failure as above has $\varepsilon_*\lesssim H^{-15}$ by Jensen. Summing squares and using \eqref{eq:gate} gives the asserted cost.
\end{enumerate}

We also need a connector test, which is local in the original and fresh edge vectors. Use the hybrid field keeping the original exterior columns and both sets of original vertical face weights, and $U^*$ inside. For a fixed patch this is an iid marginal. In the regular core case the old outer pieces, from the first left visit to the first visit at $i-\lfloor2u/3\rfloor$ and from the last visit at $i+\lfloor2u/3\rfloor$ to the last right visit, are walks in this hybrid field. Any off-band edges there keep their old weights, as do the vertical face edges. Whenever an outer piece is in the band, its offsets are within $H^{1/4}W_u$ of the core first height, far from the patch boundary. Its internal edges are therefore in $J$, where $U^*$ agrees with $U$. The no-return bound keeps the old pieces within the longitudinal range of the comparison box. For the selected $u$-bin use a deterministic comparison box of half-length $2u$ and half-width $H^{C_b}W_u$ around the bin's chart. If $B_{
m box}$ denotes that box, test $D_{\rm own\cap B_{\rm box}}-T_{B_{\rm box}}$, with both distances restricted to its edges and the own-strip distance omitting its own vertical face edges. Test all relevant endpoint pairs of separation comparable to $u$ and offsets at most $2H^{1/4}W_u$, and test the finitely many patch assignments for this bin. A failure at tolerance $H^{-B_0-5}Q_u$ implies escape of some unrestricted own-strip optimizer or the corresponding unrestricted 19.1 failure. For escape, use the same chord chart argument as in \eqref{eq:chord} with tail allowance a power of $\log H$ chosen for the desired failure. Simultaneously over the tested pairs, the optimizer stays within $2H^{1/4}W_u+C_D(\log H)^C W_u$ of the bin chart with error $O(H^{-D})$ for any prescribed $D$. A fixed box exponent, for example $C_b=2$, suffices for all fixed $D$ by taking $H$ large after $D$. On confinement, the restricted own-strip distance equals the unrestricted one, while the restricted ordinary distance is at least the free distance. The lattice union for 19.1 is bounded by a polynomial in $u,H$ times a stretched exponential in $H^{-B_0-5}Q_u$. For $u$ above a sufficiently large power of $H$ this gives any prescribed inverse power of $H$. The escape calculation and the free distance enter only this marginal estimate. On success the new connector costs at most the old outer piece plus the tolerance and is feasible in the extended strip. Apply \eqref{eq:rare} with its $J$ parameter a large enough power of $H$ for this polynomial box and the desired error, then take a still higher marginal failure power. Grouping the $u$-bins as in item 2 costs only a polynomial factor, giving loss $O(H^{-10}B_T)$. This test uses the relative local estimate and does not require a conditional probability bound given the exterior.

\subsection{Price the exterior and compare exact crossings}

For each patch restrict the allowed sites $x,y$ on the two faces to be at distance at least $3H^{1/2}W_u$ from the sides in offset coordinates. Fix the exterior, including the two omitted vertical face edge sets. The price of the pair is the sum of exterior distances from the global start to $x$ and from $y$ to the global end, allowing exterior walks. Drop infinite pairs. Let $Z$ be the best global cost avoiding the internal edges of $J$, possibly infinite. Write $P_{a'}$ for the exact minimum of the original pair price plus the full-band crossing in $U^*$ from $x+(0,a')$ to $y+(0,a')$ for $a'=0,w$. The label of a middle site with physical height $z$ is $z-a'$. With no finite pair the construction returns zero mass in both shifts. A good core crossing supplies a finite pair from the actual path. For each finite pair the path minimum is attained by positivity and a length bound. Given the exterior, a tie between different face-to-face paths would require an equality involving a differing interior edge. Atomlessness and countability give uniqueness at both shifts.

Given the exterior, all exact allowed crossings at either shift stay in $J$ with failure $O(H^{-40})$. To check uniformity, use the chord charts of the proof of \eqref{eq:chord} at slope mesh $1/Q_u$ with $O(H)$ choices. Apply (18.9) and 19.2 with a sufficiently large power of $\log H$ in the tail allowance and the logarithmic cell costs. All excursions from the respective chords are at most $C\log^C H\,W_u$. The chart slopes lie in the enlarged interval for $u$ sufficiently large as a power of $H$. This fits the permitted margin. Offsets and all reduced subcosts in the original chart are at most a fixed polynomial in $H$ in the two units, independent of $B$. Confinement gives $P_0\ge f$ by feasibility, even when the concatenation is a walk.

In the regular core case the first left and last right visits are allowed and the original prefix and suffix to those visits are exterior. Retain the true piece between the two cuts at signed distance $\lfloor2u/3\rfloor$, taking first left and last right there. It is confined internally by the no-return and range bounds, and contains the first middle visit. By the local connector test it extends to a priced walk within $\Delta/100$ of $f$, where $\Delta=H^{-B_0}Q_u$. In particular $f\le P_0\le f+\Delta/100$ there. By the fixed-face splices of Section~\ref{sec:local}, the exact unshifted optimizer and each exact shifted optimizer can be corrected to the other shift with their own prices, retaining the entire middle piece. In reduced units the cost increase is bounded by $C H^C(w/W_u)^{1/7}Q_u$. Choose $B$ large after $B_0$ so that it is at most $\Delta/100$, allowing both joins. The two changes of tangent cancel because the full endpoint displacement is the same at both shifts. Thus $|P_w-P_0|\le\Delta/100$. The splices retain from first left to last right short cuts, which bracket the middle half and all its visits, by the range bound and same-column length comparison.

In the core, whenever $Z$ is finite and $Z\le P_0+10\Delta$, one has
\[
             -10\Delta\le P_0-Z\le \Delta/100 .
\]
The second inequality uses $f\le Z$. Apply 21.4 to the zero-shift priced problem of length $2u$, with $|P_0-Z|\le11\Delta$. Given the original exterior, condition further outside the box of 21.4 in the independent full band. The target and prices are already fixed, the allowed crossings are simple, and all local substitutions in the full strip are feasible. Their range and reduced cost require $R=H^{C_R}$ for a fixed $C_R$ (in the patch's translated chart). Choose $m=\lceil H^{C_m}\rceil$ with $C_m\gamma>\max(C_R,41)$, then $B_0>C_m/2+2$ so that $11\Delta\le Q_{2u}/(20\sqrt m)$ with room for comparable units. The length cutoff ensures $2u\ge C_0m$. This gives error $O(H^{-40})$ given the exterior, on confinement. For $Z=\infty$ leave the test out. In particular on the good core $P_0<Z-10\Delta$.

We next show that the exact shifted optimizer has physical first height $Y$. The priced walk through the true middle and the corrected exact shifted optimizer are both within $3\Delta$ of the unshifted optimum. Each is also within this slack for its own pair because the price of a fixed pair cancels when comparing to its own optimal crossing. Thus the endpoint and upper cost requirements of 21.2 follow from 19.2 and the fixed polynomial allowances. Use 21.5 in the unshifted priced problem on a fixed middle interval containing the slabs of signed distances $[u/4,u/3]$ on both sides, for example the interval $[.30,.70]$ in units of the band length. Apply it on its common control with prices fixed. In these slabs take the actual simple crossings on the true and exact shifted portions. The diameter bound, with the walk modulus, holds in every column of the two slabs and yields a shared edge in each by 21.8. For the cutoffs, first choose the power for the $m$ of 21.8 for range, costs and failure, then the parameter of 21.5 to give diameter at most $m^{-2}W_{\rm slab}$, then take $B_0$ large for the needed slack as well as the bypass test. These choices precede $B$. Increase the length cutoff for $cu\ge Cm^2$ and 21.5. The conditional errors given the original exterior are $O(H^{-40})$, since the tests are for all such walks with the fixed prices. Their order along both actual pieces follows from the absence of macroscopic returns. A visit to the left slab after a middle visit, or a visit to the middle after the right slab, would give a macroscopic return. For the exact shifted path a return of this type is excluded by the same-column length comparison, using its $O(HW_u)$ range and its own-strip graph. Thus the shared vertices bracket the first middle visits on both paths. Between those vertices the two pieces minimize over the internal graph of $J$. For the true piece this follows by global substitution and for the shifted piece by full-band substitution. Both substitutions may use walks. The pieces use the same weights on $J$, so uniqueness gives equality there. In particular the shifted optimizer's label is $Y-w$. This comparison uses exact common vertices to get precision below the scale of the shift.

\subsection{Finite calculation at fixed prices}

Use a common label grid of mesh at most $H^{-B_2}W_u$, retaining the extreme permitted lattice sites on the two faces. Enlarge the middle grid window by $W_T$ on both sides. Write $c_{\bar x,\bar y}$ for the minimum of the exterior price plus $\ell_q(y-x)$ over original pairs in that grid cell, omitting empty cells or cells with no finite price. For each triple use
\[
 v=\frac{c_{\bar x,\bar y}
          +D_{\rm left}^{\rm red}(\bar x+a',\bar z+a')
          +D_{\rm right}^{\rm red}(\bar z+a',\bar y+a')}{Q_u},
\]
where the additions are vertical. The half strips omit their faces and the superscript indicates tangent subtraction. Thus the adjusted price cancels the two tangents at the exact representatives and incurs no rounding error of order the mesh times $W_u$. Write $m_*$ for the minimum of these numbers for the indicated shift.

Let $\epsilon_1=H^{-B_1}$ with $B_1$ large after $B$, and choose $B_2$ after $B_1$. In the cost comparisons below take each grid and 19.1 error at most $\epsilon_1Q_u/10$. With conditional failure $O(H^{-40})$ one has $|m_*-P_{a'}/Q_u|\le\epsilon_1$. To see the upper comparison, split an exact optimizer at its first middle visit and compare the two pieces to their own-half distances, paying simultaneous 19.1 and the oscillation tolerance. The observable half-strip tests compare with ambient band distances, which lie between the free and own-strip distances. The same bounds hold given the fixed exterior because the full band is independently completed. To see the lower comparison, unround the face pair to the one realizing its adjusted price and use the oscillation bound for the two reduced half costs with the physical grid middle fixed. This gives a priced walk through that middle with error at most $\epsilon_1 Q_u$. Every triple with $v<m_*+\epsilon_1$ gives such a walk with slack at most $3\epsilon_1 Q_u$. Its own-pair slack gives the necessary cost allowance by 19.2. Choose a fine 21.5 parameter to ensure diameter at most $w/H^2$ at the middle. This is polynomial in $H$ because $W_u/w\asymp H^{2B/3}$. Choose $B_1$ for this slack cut and so $\epsilon_1Q_u\ll\Delta$, then $B_2$ for the oscillation tolerance. The diameter test applies simultaneously to the support of the calculation.

Give a triple raw weight $(1-(v-m_*)/\epsilon_1)_+$, divide by the sum of the raw weights, and multiply by a common cutoff. For finite $Z$ the cutoff equals one when $Q_um_*\le Z-4\Delta$ and zero when $Q_um_*\ge Z-2\Delta$, with linear interpolation. For $Z=\infty$ it is one. Denote the resulting measure on the middle grid labels by $\pi_{a'}$. The number of entries and triples is polynomial in $H$ and each input coordinate changes any triple or minimum by at most a fixed multiple of its own change. If there are $K$ triples the normalization denominator is in $[1,K]$, so any set mass has Lipschitz constant $O(K/\epsilon_1+Q_u/\Delta)$ per normalized input. This is uniform over the fixed exterior prices.

For an interval $I_y=[y,y+w)$, the means of $\pi_0(I_y)$ and $\pi_w(I_y)$ conditional only on the actual exterior are equal, by integer vertical translation of the full iid band and the fixed labels, prices and gate. Conditional on a base these means can differ. Apply \eqref{eq:mix} to the two lists of reduced half-strip values, using an auxiliary base in the rest of the band independent of the actual exterior and projecting onto the inside part of the base. This bounds the centered conditional-mean norms by $H^{-D_4}$ for any fixed $D_4$ after increasing $C_{\rm in}$. The slope changes in these lists are $O(H/Q_u)$ and all lengths are comparable to $u$. Applying item 4 to centered means gives, for one deterministic interval per patch,
\[
 \norm{\big(\E[\one_G(\pi_0(I_y)-\pi_w(I_y))\mid X]\big)_j}_2
 \le 2H^{-D_4}\norm{(\Prob(G\mid X_{\rm out}))_j}_2 .
\]
Sum over interval starts relative to the beginning of each patch, padding by zero, and divide by $w$. This costs $O(h)$, so the error is $O(hH^{3-D_4}B_T)$.

For the actual height in patch coordinates, the two quantities to compare with the calculated masses are
\[
 a_{0,y}=\one_{\{Y\in I_y\}},\qquad
 a_{w,y}=\one_{\{Y-w\in I_y\}}=\one_{\{Y\in I_{y+w}\}} .
\]
In particular $b_y-b_{y+w}=\E[a_{0,y}-a_{w,y}\mid X]$. Insert $\one_G(\pi_0(I_y)-\pi_w(I_y))$ inside this conditional expectation and bound the two geometric errors $a_{a',y}-\one_G\pi_{a'}(I_y)$ separately. On the gated good core both measures have mass one by the bypass comparison and the accuracy of the cutoff. At shift $a'$ all labels lie within $w/H^2$ of $Y-a'$. Moving a point by $d'$ changes its membership in at most $2(d'+1)$ integer sliding intervals. Thus the error summed over starts and divided by $w$ is $O(H^{-2}+w^{-1})$ times the core mass, whose conditional norm is $O(B_T)$. If the path avoids $J$, then $f=Z$ and $P_0\ge Z$, so both measures are zero by the shift and grid errors. A true interval can then be affected only at a seam or a regularity failure. When the path touches $J$ outside the core the same seam and irregularity bounds apply. On any exceptional event the total geometric comparison error after division by $w$ is at most two for each measure, because each point lies in exactly $w$ windows and both masses are at most one. If the gate is off only the true mass contributes. Items 1--4 and the connector test now give
\begin{align}
 \norm{\left(\frac1w\sum_{y\in P_j}|b_y-b_{y+w}|\right)_j}_2
 \le C\big[&H^{-1/2}\log(2+h)+H^{-2}+w^{-1}\notag\\
           &+H^{-10}+H^{-12}+hH^{3-D_4}\big]B_T.             \label{eq:difference}
\end{align}
Here $D_4$ can be fixed greater than $15+2B/3$. To summarize the order of the scale choices, fix the failure powers in items 1--4 and the polynomial coarse range tests, then $B_0$ for coarse coalescence and the bypass, then $B$ for the endpoint shift, then the fine diameter, $B_1,B_2$, and $D_4$. Set the connector probability and relative selection powers with the coarse box size fixed. Finally take $C_{\rm in}$ to cover all power inequalities, including $pQ_s$ for \eqref{eq:mix}, $d/s$ for the top regularity and exterior gates, and the lower lengths for every application of the one-field estimates. The last length cutoffs follow also from $s\ge H^{3 C_{\rm in}}$, since $p\le1$.

\subsection{Iteration without fixed factors per scale}

In \eqref{eq:identity} take one factor of each square to be bounded by $2b_j^*$ and use \eqref{eq:max} and \eqref{eq:difference} on the other after summing over each patch. Since $wh=W_T$ and $(W_d/W_T)B_T^2\lesssim A_w^2$ by grouping,
\[
 A_w^2-A_{2w}^2
 \le C H^{-1/2}\log^2(2+h)\frac{W_d}{W_T}B_T^2
 \le C H^{-c} A_w^2
\qquad (c=1/4\text{ suffices}).
\]
This is \eqref{eq:relative}. The grouping constant multiplies only the error.

Choose $H=\min(pQ_s,d/s)^{1/C_{\rm in}}$ above a fixed cutoff so the error is at most $1/2$. On successive doubled widths $w$, $pQ_s\asymp p w^{1/2}$ grows geometrically and $d/s\asymp d w^{-3/2}$ decreases geometrically. With $\alpha=c/C_{\rm in}$, the error sum is bounded by
\[
 C\sum_{w\ \mathrm{eligible}}(pQ_s)^{-\alpha}
     +C\sum_{w\ \mathrm{eligible}}(d/s)^{-\alpha}.
\]
The first geometric sum is bounded from the bottom eligible width, and the second from the top. Each is bounded uniformly in $p,d$, with constants allowed to depend on the fixed eligibility cutoff. Using $-\log(1-x)\le 2x$ on $[0,1/2]$ gives a bounded product of the inverse factors in \eqref{eq:relative}. Start at width comparable to $p^{-2}$ and group by a bounded factor to reach the fixed lower eligibility cutoff. At the top cutoff $w\asymp W_d$ up to a fixed factor, and $A_w^2\le W_d/w=O(1)$ because $\sum_y b_y^w=w$. If the cutoffs cross, $d/s$ at the starting width is bounded and the result follows from $B_s\le1$. With an integer rounding at the starting width we obtain
\begin{equation}
 B_s\le C(s/d)^{1/3}\qquad (s\asymp p^{-3},\ d\ge C_0s).
                                                               \label{eq:heightsharp}
\end{equation}
Comparability constants in $s\asymp p^{-3}$ are fixed. This argument avoids a multiplicative constant at each refinement.

\section{Time and common-edge laws}

For the strip take $s=\lfloor c_3p^{-3}\rfloor$ as in Section~\ref{sec:power} on $[a_n,p_0]$. At band index $j$ from the nearer end, the variance charge in \eqref{eq:uppercharge} is $O(s^{2/3}j^{-2/3})$ by \eqref{eq:heightsharp}. With the end blocks, Efron--Stein gives
\[
 C_D(p)\lesssim s^{2/3}\left(1+\sum_{j\le n/s}j^{-2/3}\right)
                \lesssim n^{1/3}/p .
\]
On this interval $1-p$ is bounded below and $1+pN\asymp pN$. The variance bound below $a_n$ and the spectral factor $1-p$ above $p_0$ complete the upper comparison. For free passage, 19.1 gives $\norm{F-D}_2\le C$ and \eqref{eq:product}, applied to the centered difference, gives
\[
 |\sqrt{C_F(p)}-\sqrt{C_D(p)}|\le C\sqrt{1-p}.
\]
The strip lower comparison is at least $c n^{1/6}\sqrt{1-p}$ in square-root units. Thus the transfer is uniform through the independent endpoint where both covariances vanish. By the $L^2$ triangle inequality the square roots of the losses differ by at most a constant, using the paired differences divided by $\sqrt2$. Transfer the lower loss at $p=a_n$ and use concavity from zero and monotonicity above. Equation \eqref{eq:small} gives the free upper loss.

For the derivative, monotonicity gives $\mathcal D_f(p)\le 2C_f(p/2)/p$ at $p>0$, and \eqref{eq:small} controls $p$ below $a_n$. For the opposite bound choose a large fixed $K$ so the covariance comparisons imply $C_f(Kp)\le C_f(p)/2$ on $[a_n,1/(2K)]$. Then
\[
 \mathcal D_f(p)\ge\frac{C_f(p)-C_f(Kp)}{(K-1)p}
                     \gtrsim Np^{-2}.
\]
Use monotonicity below $a_n$ and $\mathcal D_f(1)=\mathcal W_1\gtrsim N$ above $1/(2K)$, including the endpoints. This proves the derivative law by finite differences of the covariance comparison.

For actual overlap put $g_e(X)=\Prob(e\in\gamma(U)\mid X)$. Then $\Gamma_f(p)=\sum_e\E g_e^2$. The derivative summand $D_e$ in \eqref{eq:product} equals an average over two independent off-edge completions given their base, taking the covariance of two capped costs of a common argument $x\sim\nu$. With thresholds $t_1,t_2$, subtract the costs from their suprema on $[a,b]$. The resulting nonnegative deficits are bounded by $b-a$ and vanish respectively unless $x<t_1$ and $x<t_2$, apart from null sets. Dropping the product of the means bounds the common-argument covariance by $(b-a)^2\nu\{x<\min(t_1,t_2)\}$. In the paired field the edge shares a common argument with probability $1-p$, independently of the off-edge pair, and both paths use it on this event below both thresholds. Thus $\Gamma_f(p)\ge (1-p)\mathcal D_f(p)/(b-a)^2$, sufficient for $p\le1/2$. For $p\ge1/2$, the product spectrum of each edge indicator makes its paired expectation decreasing. The independent lower bound $cN$ from Section~\ref{sec:product} then suffices.

Here is a fixed-scale upper comparison that works for both graphs, using geometry of their actual paths. Fix a sufficiently large integer $s$ independently of $p,n$. Assign each vertical edge to its column and each horizontal edge to the column of its right endpoint. For each interior column partition the assigned edges by the endpoint heights into bins of width $W_s$. The number of assigned edges per bin is at most a fixed $m_s$, and use implies a touch in the corresponding enlarged box, even for repeated visits or leftward traversal. By \eqref{eq:touch},
\[
 \sum_{e\text{ assigned to }i}\E g_e^2\le C_s B_s^2 .
\]
First arrival in a bin must use an incoming horizontal edge in the bin, also in the free graph. Delete for that bin the event that any of its incoming edges has weight below $a+\eta$. This event is local with probability at most $m_s\nu([a,a+\eta))$. By \eqref{eq:rare}, choosing $J$ large and then $\eta$ small, the deleted vector has norm at most $B_s/2$ for $d\ge 4J^2s$. The remaining bin masses satisfy $b'_k\le\sum_{e\in I_k\text{ incoming}}h_e$. Squaring, using disjoint bins and \eqref{eq:cap}, gives $B_s^2\le C_{s,\eta}\sum_{e\text{ incoming to }i}D_e(p)$. Sum over $i$, with each incoming edge charged once. The expected length charged to the bounded-width end regions is $O(1)$, including all free excursions beyond the two faces. Cut at the last visit to a fixed interior column just beyond the left end region and use 19.3 and the length of a coordinate connection to that visit. Reverse for the other end. The constant is absorbed by $\mathcal D_f(1)\gtrsim N$. This proves $\Gamma_f(p)\lesssim\mathcal D_f(p)$ for both graphs, including independence at $p=1$. At $p=0$ the paths coincide and their length is between $n$ and $Cn$. The derivative bounds give $\mathcal D_f(0)\asymp n$ and $\mathcal D_f(1)=\mathcal W_1\asymp N$, completing Theorem~\ref{th:main}.

\section{The spectral size and prediction with random masks}

Define a nonempty random set $S$ by $\Prob(S=A)=\norm{f_A}_2^2/C_f(0)$. This is the spectral sample in variance units. The two endpoint derivatives show $\E|S|\asymp N$ and $\Prob(|S|=1)\asymp 1/N$. For every $N^{-1}\le x\le1$,
\begin{equation}
                        \Prob(|S|\le xN)\asymp x .           \label{eq:spectral}
\end{equation}
Indeed $R_f(p)=\E(1-p)^{|S|}$. At $p=1/(2xN)$ the integrand is at least $1/2$ on the event by Bernoulli's inequality, proving the upper bound. For $xN\ge 2L$ take $p=L/(xN)\le1/2$. The contribution from $|S|>xN$ is at most $e^{-L/2}R_f(p/2)$. The ratio $R_f(p/2)/R_f(p)$ is bounded, so a fixed large $L$ leaves mass at least $c x/L$. For $xN<2L$ use the singleton bound. Conversely the covariance comparison follows from this size estimate by geometric summation,
\[
 R_f(p)=p\sum_{j\ge1}(1-p)^j\Prob(|S|\le j),
\]
and a lower test at $j=\lfloor\min(N,1/p)\rfloor$ for $p\le1/2$ or the singleton for $p>1/2$. The critical-percolation estimates of Garban, Pete and Schramm \cite{GPS}, and the differential approach of Tassion and Vanneuville \cite{TV}, concern crossing indicators and their spatial or dynamical structure. Here \eqref{eq:spectral} describes only the size distribution up to constants.

The laws of $|S|/N$ are tight by the mean bound. Along any subsequence with a weak limit $L_*$ their correlation at $p=\lambda/N$ converges to $\E e^{-\lambda L_*}$, locally uniformly by the derivative bound. For fixed $\lambda$, tightness justifies replacing $(1-\lambda/N)^{|S|}$ by $e^{-\lambda |S|/N}$. The large-$\lambda$ bound implies $\Prob(L_*=0)=0$, and the small-$\lambda$ loss and monotone convergence give $0<\E L_*<\infty$. These conclusions allow different transforms on different subsequences.

When $pN\to\infty$ the joint characteristic function of the two centered, standardized times differs from the product of its marginals by a quantity tending to zero. For bounded Lipschitz tests of the two copies, association bounds the absolute covariance by the product of their Lipschitz constants times the covariance of the underlying standardized times. This follows by applying association to increasing linear majorants plus and minus the tests, as in \eqref{eq:mix}. Apply it to real and imaginary parts. For finite lists at lengths comparable to $n$, the same argument with linear combinations of coordinate Lipschitz constants and conditional Cauchy--Schwarz bounds the cross terms by products of square-root paired variances. At $pN\to0$ the paired standardized differences tend to zero in $L^2$ by the loss bound.

For prediction with a visible Bernoulli mask that reveals each edge with probability $1-p$, let $\mathcal F$ be the mask together with its revealed weights. Two independent completions given $\mathcal F$ agree on the visible coordinates and use independent weights elsewhere. Their joint law is the redraw pair and their covariance is $\Var(\E[f\mid\mathcal F])$. Thus normalized mean-square error is exactly $1-R_f(p)$. For prediction from the full noisy field with the mask hidden, reversibility makes the conditional mean of the centered time equal to the retention operator $T_{1-p}$ applied to it in the noisy field. The square of its norm is
\[
 \sum_{S\ne\varnothing}(1-p)^{2|S|}\norm{f_S}_2^2
        =C_f(2p-p^2).
\]
The resulting normalized error is $1-R_f(2p-p^2)$. At $p=0$ both records determine the time and at $p=1$ both explain zero variance. In either experiment vanishing normalized error is equivalent to $p=o(n^{-1/3})$, and a uniformly positive explained fraction is equivalent to $p=O(n^{-1/3})$. The two formulas give averaged risks over the experiments, with potentially different risks for individual masks.

\section{Static observation with independent designs}\label{sec:obs}

Here the observer chooses a set of edges $A$ independently of the weights with $\E|A|\le B$. The record contains the set and its weights. For a centered time $f$, $P_A f=\E[f\mid X_A]$ is the optimum predictor at fixed $A$ and its explained fraction is $\norm{P_A f}_2^2/\Var f$. Write $\operatorname{clue}(f\mid A)$ for this fraction. The product identity $\operatorname{clue}(f\mid A)=\Prob(S\subseteq A)$ is the spectral identity of Galicza and Pete \cite[(2.5) and Section 2.3 of the preprint]{GalPete}. Their Theorem 2.8 gives the independent random-set revealment bound and Section 2.4 treats approximate symmetry. The static estimate below uses translations and only the one-field inputs. The query problem of Karntikoon et al. \cite[Theorem 1.2]{Hints} targets multiplicative accuracy in the total distance, with a query bound under a continuous doubling hypothesis. The variance here has order $n^{2/3}$ around a mean of order $n$.

\begin{theorem}\label{th:obs}
Under the one-field hypotheses of Section~\ref{sec:inputs}, for designs independent of the weights with $\E|A|\le B$, the optimal expected explained fraction for a single request and $B\ge1$ is comparable to
\[
                      \min\{1,(B/n^{5/3})^{2/5}\}.
\]
For $M$ distinct requests at $(n,k_j)$ with pairwise slope separation at least $\kappa_1/M$ for a fixed $\kappa_1>0$, put $B_*=n^{5/3}\min(M,n^{1/3})$. Uniformly along such families, $B=o(B_*)$ forces the optimal average explained fraction to tend to zero. For every $\eta>0$ a deterministic record of size at most $C_\eta B_*$ gives normalized expected squared error at most $\eta$ for each request. These two statements also give the order of the budget when performance is measured on the worst fixed request.
\end{theorem}

\begin{proof}
First consider displacement of both endpoints by an integer vector $z$ in the same field, with $|z_1|\le r/4$ and $|P_q(z)|\le W_r$, for $r$ between a fixed large cutoff and $n/10$. Translate the strip too when appropriate. Denote the resulting time by $f_z$ and the original unnormalized time by $f$. Then
\begin{equation}
                        \norm{f_z-f}_2\le C Q_r.            \label{eq:disp}
\end{equation}
In the plane, retain the segment between first hits at columns $r,n-r$ and reconnect the two ends. The offsets at the old cuts, in $W_r$ units, have uniform stretched exponential tails by 19.3. For the far cut use the all-visit version by reversal. All new connectors have length in horizontal units between $3r/4$ and $5r/4$. By 19.2 the old end pieces are bounded below in reduced costs and the new connectors above by polynomials in the range and cost variables times $Q_r$. In particular the quadratic excess is $O((1+Z)^2 Q_r)$ when the offsets are at most $(1+Z)W_r$. If the displacement exceeds the upper tolerance, then $1+Z\gtrsim r^{1/3}$ and a coordinate route of cost $O(r+(1+Z)W_r)$ still costs $O((1+Z)^2Q_r)$ in these units. The tests are simultaneous at the old cut sites. The changed tangent terms sum to zero. Reverse the roles to bound the other sign, with cuts at distances comparable to $r$ from the shifted ends and inside the same admissible separation for connectors. The resulting bound has a uniform second moment. Transfer each free value to its own strip by 19.1. This proves \eqref{eq:disp} for each deterministic translation.

Let $M_r$ average translation operators over the $\asymp r^{5/3}$ shifts of \eqref{eq:disp}. They commute and are $L^2$ contractions. For every centered finite-coordinate function $g$ and deterministic $A$ of size $b_0$,
\begin{equation}
 \norm{P_A M_r g}_2^2\le \E_z\norm{P_{A-z}g}_2^2
               \le \min(1,Cb_0/r^{5/3})\norm{g}_2^2 .       \label{eq:proj}
\end{equation}
The first inequality is Jensen and stationarity. For the second, fix one edge from each nonempty spectral component of $g$. Its survival under projecting onto $A-z$ has probability at most the largest chance of any fixed edge belonging to $A-z$. This is at most $Cb_0/r^{5/3}$ by counting translations of that edge into $A$. Orthogonality proves the bound.

Use dyadic scales $r_j$ from a fixed cutoff to $r_m\asymp n/10$, $r_m\le n/10$. For centered $f$ telescope
\[
 f=\sum_{j=0}^{m}\left(\prod_{h<j}M_{r_h}\right)(I-M_{r_j})f
       +\left(\prod_{h\le m}M_{r_h}\right)f.
\]
For $j\ge1$, commute $M_{r_{j-1}}$ to the outside immediately inside $P_A$, and use \eqref{eq:proj}, the contractions and \eqref{eq:disp}. The initial term has bounded norm. For the final term use $\norm{f}_2\lesssim n^{1/3}$ and \eqref{eq:proj} at the largest scale. For $b_0\ge1$ this gives
\begin{align*}
 \norm{P_A f}_2
 &\lesssim 1+\sum_{j=1}^m\min(r_j^{1/3},\sqrt{b_0}\,r_j^{-1/2})
                 +\min(n^{1/3},\sqrt{b_0}\,n^{-1/2})\lesssim b_0^{1/5}.
\end{align*}
Split the geometric series at $r=b_0^{3/5}$. Square and divide by the variance. For $b_0=0$ the projection vanishes. Jensen for the independent random set gives the upper bound of the single-request assertion.

For its lower bound use the first arrival at column $r$ for a fixed $r$ in the same scale range. With probability bounded below, its offset is at most $H W_r$ and the prefix has reduced cost at least $-H Q_r$, for a large fixed $H$. Indeed first choose the offset cutoff by 19.3 and then use the uniform lower bound from 19.2 on that window, enlarging the cost cutoff as needed. The prefix can backtrack. Record a deterministic tube ending at column $r$ of width $C_H W_r$, costing at most $K_H r^{5/3}$ edges. Let $G$ be the decreasing event that all allowed arrival sites have a face-omitted crossing from the origin in the tube of reduced cost at most $-(H+1)Q_r$. The positive chance of $G$ is the favorable crossing consequence of 21.3 and its proof given in Section~\ref{sec:inputs}. Couple the field to its law given $G$ by only lowering the tube weights. One construction exposes the tube coordinates sequentially with shared uniforms for the original and conditioned variables. For every admissible conditioned history, the likelihood of $G$ as a function of the current coordinate is decreasing, so its conditional quantile is below the original quantile. Outside the tube keep the old field. On the old good prefix event, replace the old prefix by the favorable crossing and retain the old suffix, which only becomes cheaper. The tangent terms agree at the joining site, giving a saving of at least $Q_r$. Elsewhere monotonicity gives a nonnegative saving. Thus
\[
 -\Cov(f,\one_G)=\Prob(G)(\E f-\E[f\mid G])\gtrsim Q_r.
\]
Since $G$ is measurable from the record, Cauchy--Schwarz gives $\norm{P_A f}_2^2\gtrsim Q_r^2$. Choose $r$ of order $\min(B^{3/5},n)$ with the constant small enough for the tube to fit in the budget. For bounded $1\le B$ below the first fixed tube cost, record that tube with probability $\min(1,B/|A_{\rm tube}|)$ and otherwise record the empty set. This completes the one-request comparison.

For many requests let $f_j$ denote the centered times divided by their original standard deviations. For fixed $\delta\in(0,1/10)$ put $r_0=\lceil\delta n\rceil$. The centered time to the same destination from $(r_0,\lfloor q_j r_0\rceil)$, in its own face-omitted strip, differs from the original centered time in $L^2$ by at most $C Q_{r_0}$. To verify this, first work in the plane and compare the two prefixes by cutting at column $2r_0$ and reconnecting in each direction, as in \eqref{eq:disp}. The changed tangent is deterministic and disappears on centering. The shorter slope differs by $O(1/n)$, hence remains on the enlarged chart. Use 19.1 for each required strip transfer. After division by the original standard deviation the error is $O(\delta^{1/3})$.

Let $T_j$ be the tube of transverse radius $R W_n$ about the original slope, trimmed to edges with first coordinates at least $r_0$ and truncated to a fixed deterministic search box. The shorter strip path stays inside this tube with probability $1-o_R(1)$ uniformly at fixed $\delta$, by 19.3 summed over dyadic distances with threshold proportional to $R(n/r)^{2/3}$. On two completions of the tube, their shorter passage times agree whenever both paths stay there, since each is a feasible competitor in the other. The fourth moment on scale $Q_n$, from 19.2 and the regular slope, bounds the average squared difference on escape by Cauchy--Schwarz. The projection error of the shorter normalized variable is $o_R(1)$ in norm. Hence
\[
 \norm{f_j-P_{T_j}f_j}_2\le C\delta^{1/3}+o_R(1)+o_n(1).
\]
Taking $R$ large makes the second term small at fixed $\delta$. For any two deterministic edge sets the projections commute and $P_A P_{T_j}=P_{A\cap T_j}$ by coordinate independence. The single-request upper bound, followed by Jensen over $j$ and the random record, now gives
\[
 \frac1M\sum_j\E\norm{P_A f_j}_2^2
 \lesssim \delta^{2/3}+o_R(1)+o_n(1)
                 +C_{R,\delta}(B/B_*)^{2/5}.
\]
Indeed an edge in the trimmed tubes restricts $q_j$ to an interval of length $O(RW_n/(\delta n))$. Separation bounds multiplicity by $C_{R,\delta}(1+M/N)$ and hence the average intersection size by $C_{R,\delta} B(1+M/N)/M$. For $B=o(B_*)$, first take $n$ to infinity, then $R$ to infinity at fixed $\delta$, then $\delta$ to zero. This proves necessity for the average and therefore also for the worst fixed request.

For sufficiency record the union of the untrimmed tubes of radius $R W_n$, or the entire deterministic box if smaller. For free paths the excursions beyond each face are controlled by the length up to the last visit of column 1, using 19.3 and a coordinate competitor, and reversing about the other endpoint. The same dyadic tail estimate thus gives escape probability tending uniformly to zero as $R$ increases. The two-completion argument and fourth-moment bound give arbitrarily small normalized expected squared error for each request. The count of edges is at most $C_R\min(M n^{5/3},n^2)$. The $2/5$ exponent is a single-request bound. The many-request conclusion is the budget threshold. In the necessity estimate the coefficient of $(B/B_*)^{2/5}$ depends on the trimming fraction and tube width, which are held fixed before taking the limit in $n$. Performance here is normalized expected squared error for each fixed request, averaged over the field and any independent design randomness.
\end{proof}

\Needspace{12\baselineskip}
\section*{AI disclosure}

This contribution contains a mix of human-written and AI-generated text.

Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.3 and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}